\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=27mm,bottom=27mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage[proportional]{libertinus-type1}
\usepackage{libertinust1math}
\usepackage{xcolor,fancyhdr,titlesec,tcolorbox,needspace}
\definecolor{titleink}{HTML}{15385C}
\definecolor{sectionink}{HTML}{1B5182}
\definecolor{tealink}{HTML}{006C70}
\definecolor{linkink}{HTML}{075D83}
\definecolor{mutedink}{HTML}{496277}
\definecolor{resultline}{HTML}{128887}
\definecolor{resultpaper}{HTML}{EFF8F7}
\usepackage[colorlinks=true,allcolors=linkink,pdfencoding=auto,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{
  pdftitle={Limiting distribution and upper tails of maximal cubic character sums},
  pdfauthor={Zikang Dong, Bin Feng, Ruihua Wang, Guang-Liang Zhou},
  pdfsubject={Analytic number theory},
  pdfkeywords={cubic characters, character sums, limiting distribution, Euler products}}
\titleformat*{\section}{\normalfont\Large\bfseries\color{sectionink}}
\titleformat*{\subsection}{\normalfont\large\bfseries\color{tealink}}
\titleformat*{\paragraph}{\normalfont\normalsize\bfseries\color{titleink}}

\allowdisplaybreaks[2]
\newtheoremstyle{paperresult}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries\color{tealink}}{.}{0.55em}{}
\theoremstyle{paperresult}
\newtheorem{theorem}{Theorem}
\newtheorem*{truncation}{Truncation lemma}
\newtheorem*{corollary}{Corollary}
\tcolorboxenvironment{theorem}{
  sharp corners,boxrule=0pt,leftrule=2pt,
  colback=resultpaper,colframe=resultline,
  boxsep=0pt,left=9pt,right=9pt,top=6pt,bottom=6pt,
  before skip=9pt,after skip=9pt}
\newcommand{\sub}[1]{\paragraph{#1.}}
\newcommand{\LN}{\cite{LN}}
\newcommand{\DW}{\cite{DW}}
\newcommand{\DD}{\cite{DDLL}}
\newcommand{\Dong}{\cite{D}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F_3(Q)}
\newcommand{\R}{\operatorname{Re}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ov}{\overline}
\newcommand{\tinyend}{\qed}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\authorcontact}[5]{%
  \par\addvspace{12pt}\noindent
  \begin{minipage}{\linewidth}
    \raggedright
    \hypertarget{#1}{\textcolor{titleink}{\textbf{#2}}}\hfill\href{mailto:#5}{#5}\par
    #3,\par
    #4
  \end{minipage}\par}

\title{\bfseries\color{titleink}Limiting distribution and upper tails\\
of maximal cubic character sums}
\author{\hyperlink{author-dong}{Zikang Dong}\qquad
        \hyperlink{author-feng}{Bin Feng}\qquad
        \hyperlink{author-wang}{Ruihua Wang}\qquad
        \hyperlink{author-zhou}{Guang-Liang Zhou}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We determine the limiting distribution of the maximum absolute partial sum
of a uniformly chosen primitive cubic character of conductor \(q\le Q\),
\(3\nmid q\), after normalization by \(\sqrt q\). The limit is the law of
the supremum norm of a random Fourier series. We compare the distribution
functions uniformly at shifted thresholds. For each auxiliary character
whose Euler product is within a fixed factor of the maximum, we determine
the leading term of the gain from optimal truncation, with relative error
\(O((\log h)/h)\), where \(h\) is the order of the cube of the auxiliary
character. Maximizing the corrected products gives strict bounds for the
upper quantiles with a
shrinking error in the correction coefficient. For thresholds tending to
infinity more slowly than the maximal product, the arithmetic and random
upper tails at the same threshold agree up to a relative error
\(O_A(R^{-A})\) for every fixed \(A>0\), where \(R\) is the negative
logarithm of the arithmetic tail probability.

\medskip
\noindent\textbf{\textcolor{tealink}{Keywords.}} Cubic characters, character sums,
limiting distributions, upper quantiles, random Fourier series.
\end{abstract}

\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\setcounter{tocdepth}{2}
\clearpage

\section{Introduction and main results}\label{sec:intro}

Let \(\F\) be the family of primitive Dirichlet characters of order
three and conductor \(q\le Q\) with \(3\nmid q\). We write \(\PP_Q\)
for the uniform probability measure on \(\F\) and \(\E_Q\) for the
corresponding expectation. Following Lamzouri and Nath~\LN, we put
\[
 M(\chi)=\frac1{\sqrt q}\max_{0\le t\le q}
                 \left|\sum_{1\le n\le t}\chi(n)\right|,
 \qquad F_Q(V)=\PP_Q(M\le V).
\]
Throughout, \(1-F_Q(V)=\PP_Q(M>V)\) is the strict upper tail.

At a fixed threshold \(V\), we seek the limiting distribution of
\(M(\chi)\) as \(Q\to\infty\). When \(V\) grows, even a small error
in \(F_Q(V)\) can obscure the entire upper tail. We therefore study
both the threshold at which the tail reaches a prescribed size and
the relative accuracy of the limiting law at a given threshold.

Write \(\Lambda=\log Q\), \(\beta=3\sqrt3/(2\pi)\), \(\delta=1-\beta\)
and \(e(x)=\exp(2\pi i x)\). Let \(\log_j\) denote the \(j\)-fold
iterated natural logarithm. Lamzouri and Nath~\cite[Theorem~1.1]{LN}
determined the scale of the upper tail for growing thresholds up to
\((\log_2 Q)^\beta(\log_3 Q)^{-1/4-\epsilon}\), with \(\epsilon>0\)
fixed and small. Building on the finite Euler products of Dong and
Wang~\DW{} and the estimates of Dong~\Dong{}, we extend this range
and determine the sign and size of the first correction to the threshold.

\subsection{The limiting distribution}\label{sec:model}

Let \((Y_p)_p\) be independent random variables indexed by the primes. If \(p\equiv1\pmod 3\), set \(\PP(Y_p=0)=2/(p+2)\). For all other primes this probability is zero. Conditional on \(Y_p\ne0\), the variable \(Y_p\) is uniform on the three cube roots of unity. Set \(Y(1)=1\) and extend the values \(Y_p\) by complete multiplicativity, so that \(Y(n)=\prod_{p^j\parallel n}Y_p^j\).

Let \(P^+(n)\) denote the largest prime factor of \(n\), with \(P^+(1)=1\).
An integer \(n\) is \(x\)-smooth if \(P^+(n)\le x\).
For any completely multiplicative function \(g\) with \(|g|\le1\), put
\[
 \mathcal S_x(g;\alpha)=\frac1\pi\sum_{P^+(n)\le x}
       \frac{g(n)\sin(2\pi n\alpha)}{n},\qquad
 M_x(g)=\sup_{0\le\alpha\le1}|\mathcal S_x(g;\alpha)|.
\]
For fixed \(x\) the series converges absolutely and uniformly in \(\alpha\)
since \(\sum_{P^+(n)\le x}1/n=\prod_{p\le x}(1-1/p)^{-1}\).
In Section~\ref{sec:arithmetic} we prove that \(\mathcal S_x(Y;\cdot)\)
converges almost surely in the uniform norm to a continuous random
function \(\mathcal S_\infty\). Put
\[
 M_\infty=\|\mathcal S_\infty\|_\infty,\qquad
 F_\infty(V)=\PP(M_\infty\le V).
\]

\begin{theorem}\label{thm:limit}
Fix \(0<\gamma<1/4\). Put \(\eta=\Lambda^{-1/2+\gamma}\) and \(E_Q=C_\gamma\exp(-\Lambda^{\gamma/3})\), where \(C_\gamma\) is sufficiently large. For all sufficiently large \(Q\), uniformly in \(V\in\mathbb R\),
\begin{equation}\label{eq:shift}
 F_\infty(V-2\eta)-E_Q\ \le F_Q(V)\le
 F_\infty(V+2\eta)+E_Q.
\end{equation}
Consequently, \(F_Q(V)\to F_\infty(V)\) at every continuity point of \(F_\infty\).
\end{theorem}

The shifts in \eqref{eq:shift} allow for possible atoms of the limiting
distribution. We return to the problem of removing them in
Section~\ref{sec:common}.

\subsection{Upper quantiles and finite Euler products}\label{sec:products}

For an odd primitive character \(\xi\bmod m\), put \(h_\xi=\ord(\xi^3)\).
The order \(h_\xi\) is even since \(\xi^3(-1)=-1\).
For \(X\ge2\), define
\[
 E_\xi(X)=\prod_{\substack{p\le X\\p\nmid m}}
  \max_{\zeta^3=1}\frac{A_p(\zeta\ov{\xi(p)})}{|1-\zeta\ov{\xi(p)}/p|},
 \qquad K_\xi(X)=\frac{\sqrt m}{\pi\varphi(m)}E_\xi(X),
\]
where \(A_2(v)=\max(1,|1-v|)\) and \(A_p(v)=1\) for \(p>2\).
The factor at \(2\) arises from the choice between the denominators
\(m\) and \(2m\) in the rational approximation used in
Section~\ref{sec:pointwise}.

For sufficiently large \(X\), let \(\xi\) range over odd primitive
characters of conductor \(m\le(\log X)^7\) and set
\[
 P_X=\max_\xi K_\xi(X),\qquad
 \mathcal X_X=\{\xi:K_\xi(X)\ge P_X/3\}.
\]
Thus \(P_X\) is the maximum in Theorem~1 of Dong and Wang~\DW{} at the
parameter \(e^X\). A partial sum can exceed the value of the full
product. To measure this gain, we use the positive numbers \(Z_h\)
defined in Section~\ref{sec:correction}, which satisfy
\(-\log Z_h\sim\tfrac32 h\log h\). For real \(c\), write
\[
 P_X[c]=\max_{\xi\in\mathcal X_X}K_\xi(X)(1+cZ_{h_\xi}).
\]
By \eqref{eq:order-bounds}, \(h_\xi\to\infty\) uniformly on \(\mathcal X_X\).
The function \(c\mapsto P_X[c]\) is continuous and strictly increasing,
since it is the maximum of finitely many affine functions of positive slope.
In particular, \(P_X[0]=P_X\).

For \(0<t<1\), let \(F_Q^{-1}(t)=\inf\{v:F_Q(v)\ge t\}\).
For a sufficiently large absolute constant \(C_0\), put
\[
 \epsilon_X=C_0\log_3 X\sqrt{\frac{\log_4 X}{\log_2 X}},
 \qquad
 \rho_X=\exp\!\left\{-\tfrac12\sqrt{\log_2 X}\,(\log_3 X)^{1+2\delta}\right\}.
\]

\begin{theorem}\label{thm:location}
If \(X\to\infty\) and \(X\le\Lambda\rho_\Lambda^2\), then
\begin{equation}\label{eq:quantile}
 \begin{gathered}
 F_Q\big(P_X[1-\epsilon_X]\big)<1-e^{-X}
                       <F_Q\big(P_X[1+\epsilon_X]\big),\\
 P_X[1-\epsilon_X]<F_Q^{-1}(1-e^{-X})<P_X[1+\epsilon_X].
 \end{gathered}
\end{equation}
If \(V\to\infty\) and \(V\le P_\Lambda[1-\epsilon_\Lambda]\), then
\(0<F_Q(V)<1\) eventually. With \(R=-\log(1-F_Q(V))\) and \(D=\log R\),
we have
\begin{equation}\label{eq:inverse}
 P_R[1-\epsilon_R]< V <P_R[1+\epsilon_R]
\end{equation}
and
\begin{equation}\label{eq:deviation}
 D=V^{1/\beta}(\log V)^{1/(4\beta)+o(1)},\qquad
 \frac{V}{P_R}-1=\exp\{-(\log V)^{1/2+o(1)}\}>0.
\end{equation}
In the range of \eqref{eq:quantile}, \eqref{eq:deviation} also holds with
\(V=F_Q^{-1}(1-e^{-X})\), \(R=X\) and \(D=\log X\).
\end{theorem}

Since \(\epsilon_X\to0\), the correction coefficient tends to one.
The two threshold estimates can be written as
\[
 F_Q^{-1}(1-e^{-X})=P_X[1+O(\epsilon_X)],\qquad
 V=P_R[1+O(\epsilon_R)]
\]
in their respective ranges. The error is inside the brackets because
the maximizing character can change with the coefficient. The quantile
statement uses the prescribed \(X\), even at a jump of \(F_Q\).

In the notation of Dong~\cite[(1.3), (3.1), (3.4) and Lemma~4.4]{D},
\(\mathcal P(x)=P_{\log x}\). For fixed \(0<\eta<1\) and \(V\to\infty\)
with \(V\le(1-\eta)P_\Lambda\), equation (4.12) of that paper gives
\(V/P_R-1=O(\log_3 V/\log V)\). The endpoint
\(P_\Lambda[1-\epsilon_\Lambda]\) exceeds \(P_\Lambda\) for large \(Q\).
In this larger range \eqref{eq:deviation} gives the sign and logarithmic
scale of the deviation.

\Needspace{19\baselineskip}
\subsection{Relative errors at a common threshold}\label{sec:common}

We now compare \(1-F_Q(V)\) directly with \(1-F_\infty(V)\).
As above, write \(R=-\log(1-F_Q(V))\), with \(-\log 0=+\infty\).

\begin{theorem}\label{thm:relative}
\begin{subequations}
Suppose \(V\to\infty\) and \(V=o(P_\Lambda)\). Then \(0<F_Q(V)<1\) eventually, \(R\to\infty\), and for every fixed \(A>0\),
\begin{equation}\label{eq:relative}
 1-F_Q(V)=\bigl(1-F_\infty(V)\bigr)\bigl(1+O_A(R^{-A})\bigr).
\end{equation}
In \eqref{eq:relative} one may replace \(R\) by \(-\log(1-F_\infty(V))\).

More precisely, for fixed \(0<\gamma<1/4\) put
\[
 h_*=\min_{\xi\in\mathcal X_R}h_\xi,\qquad
 P_1=\min\{R^{(3/2-\gamma)h_*},\,\Lambda^{1/2-\gamma}\}.
\]
Then
\begin{equation}\label{eq:explicit}
 \frac{|F_Q(V)-F_\infty(V)|}{1-F_Q(V)}
 \ll_\gamma\sqrt{\frac{R\log P_1}{P_1}}.
\end{equation}
\end{subequations}
\end{theorem}

Here \(P_1\) is the left endpoint of the prime interval used to bound
the probability of a short interval around \(V\) relative to the strict
upper tail.

\subsection{The correction for an auxiliary character}\label{sec:correction}

Let \(h=h_\xi\) and set \(d(v)=\max_{\zeta^3=1}\R(\zeta\ov v)\)
for \(|v|=1\). Since \(d(v)\) depends only on \(v^3\) and
\(\xi^3\) takes each \(h\)th root of unity equally often, the mean of
\(d(\xi(a))\) over the reduced residue classes modulo \(m\) is
\begin{equation}\label{eq:mean-projection}
 a_h=\frac1h\sum_{j=0}^{h-1}d\big(e(j/(3h))\big)
     =\frac{\sin(\pi/3)}{h}\cot\frac{\pi}{3h}.
\end{equation}
The last identity follows by summing a geometric progression. In particular, \(3/4\le a_h<\beta\) and \(a_h=\beta+O(h^{-2})\).

For large \(h\) and \(h\le u\le 2h\), put
\[
 C(t)=a_h\int_0^1\frac{e^{tx}-1}{x}\,dx,\qquad
 C'(\tau)=u,\qquad I(u)=\tau u-C(\tau).
\]
The equation \(C'(\tau)=u\) determines a unique \(\tau=\tau(u)>0\) since \(C'\)
increases strictly from \(a_h\) to infinity on \([0,\infty)\). Define
\[
 \Psi_h(u)=\tan\!\left(\frac{\pi}{3h}\right)
 \left(C(\tau)+\frac{u}{\tau C''(\tau)}
              +\frac{uC'''(\tau)}{2C''(\tau)^2}-\frac12\right).
\]
Let \(u_h\) solve \(\Psi_h(u_h)=\pi/2\) on this interval and put \(\tau_h=\tau(u_h)\). Define
\[
 Z_h=\frac{\Psi_h'(u_h)\exp[-I(u_h)]}
              {e\,\tau_h^2\sqrt{2\pi C''(\tau_h)}}.
\]
We prove the existence and uniqueness of \(u_h\) in
Section~\ref{sec:phase} and obtain \(-\log Z_h\sim(3/2)h\log h\)
in Section~\ref{sec:optimization}.

\sub{Outline of the proofs}
In Section~\ref{sec:limit} we compare the character sum and the random
Fourier series by retaining the same small primes. This proves
Theorem~\ref{thm:limit}. Sections~\ref{sec:grouping} and~\ref{sec:critical}
analyze the effect of truncating a smooth sum. The real part of a
complex Poisson tail changes sign near \(u_h\). Optimizing the cutoff
just beyond this point gives the correction \(Z_h\). In
Section~\ref{sec:location} we use the resulting estimate to prove
Theorem~\ref{thm:location}.

Section~\ref{sec:relative} proves Theorem~\ref{thm:relative} by comparing
the mass of a short interval with the mass of the strict upper tail.
We vary the values at a set of large primes and count the resulting
configurations along a random chain of nested subsets. The first
grouping in Section~\ref{sec:firstgroup} suffices for \eqref{eq:relative}.
The sharper estimate \eqref{eq:explicit} also uses a lower bound for the
cutoff from Section~\ref{sec:critical}. Neither estimate requires the
asymptotic formula \eqref{eq:gain} for the gain from truncation.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\section{Proof of Theorem~\ref*{thm:limit}}\label{sec:limit}

Fix \(0<\gamma<1/4\) and take \(\eta\) and \(E_Q\) as in
Theorem~\ref{thm:limit}. We first compare the laws of the prime values
up to a common cutoff. We then show that the contributions of the
remaining primes are small in both models.

\subsection{The joint distribution at small primes}\label{sec:joint}

By Proposition~2.1 and Lemma~3.5 of Darbar, David, Lal\'in and Lumley~\DD, we have \(\#\F\asymp Q\) and, uniformly for \(\rad n=\prod_{p\mid n}p\le Q^{1/100}\),
\begin{equation}\label{eq:moment-transfer}
 \E_Q\chi(n)=\E Y(n)+O(Q^{-1/4}).
\end{equation}
To see this, reduce each positive exponent modulo three to its representative in \(\{1,2,3\}\). This preserves the zero values and gives an integer at most \((\rad n)^3\). For a noncube, \(\E Y(n)=0\). For a cube, the main term is the product of \(p/(p+2)\) over \(p\mid n\) with \(p\equiv1\pmod 3\). After division by the size of the family, the respective error bounds for cubes and noncubes are
\[
 O_\varepsilon\big(Q^{-3/8+\varepsilon}\prod_{p\mid n}3\big),\qquad
 O\big(Q^{-1/2}\sqrt{\rad n}\log Q\,(\log(2\rad n))^{3/2}\big).
\]
Since \(\rad n\le Q^{1/100}\), there are \(O(\log Q/\log_2 Q)\) distinct prime factors. Thus \(\prod_{p\mid n}3=Q^{o(1)}\), and both bounds suffice for \eqref{eq:moment-transfer}.

Set \(Y_*=10^{-3}\Lambda\). For \(2\le x\le Y_*\), the total variation distance between the joint laws satisfies
\begin{equation}\label{eq:joint-law}
 d_{\rm TV}\!\left(\mathcal L_Q((\chi(p))_{p\le x}),
                \mathcal L((Y_p)_{p\le x})\right)\ll Q^{-1/5}.
\end{equation}
Indeed, the indicator of \(\chi(p)=0\) is \(1-\chi(p)^3\), and that of \(\chi(p)=\zeta\), where \(\zeta^3=1\), is \(\frac13\sum_{j=1}^3(\chi(p)/\zeta)^j\). The sums of the absolute values of their coefficients are \(2\) and \(1\), respectively. Multiplying the indicators and summing over all value vectors gives a total coefficient bound of \(5^{\pi(x)}=Q^{o(1)}\), where \(\pi(x)\) counts primes up to \(x\). The prime number theorem gives \(\rad n\le\prod_{p\le x}p<Q^{1/100}\) for each monomial. We may therefore apply \eqref{eq:moment-transfer} term by term.

In particular, \(M_x(\chi)\) and \(M_x(Y)\) depend only on the values at these primes. Their distribution functions differ by \(O(Q^{-1/5})\) uniformly on \(\mathbb R\).

\subsection{Reduction to sums over primes}\label{sec:primemoments}

In view of \eqref{eq:joint-law}, it suffices to establish the almost sure
convergence of the model and to show that
\begin{equation}\label{eq:finite-model}
 \begin{aligned}
 \PP_Q(|M-M_{Y_*}(\chi)|>\eta)&\ll e^{-\Lambda^{\gamma/3}},\\
 \PP(|M_\infty-M_{Y_*}(Y)|>\eta)&\ll e^{-\Lambda^{\gamma/3}}.
 \end{aligned}
\end{equation}
For example, outside the first exceptional set, \(M\le V\) implies \(M_{Y_*}(\chi)\le V+\eta\). Transfer the latter event to the model by \eqref{eq:joint-law} and then apply the second estimate in \eqref{eq:finite-model}. This gives the upper bound in \eqref{eq:shift}. Starting from \(M_\infty\le V-2\eta\) and reversing the argument gives the lower bound.

\sub{Uniform estimates for sums over primes}
Take \(a_0=10^{-7}\gamma\). For a dyadic interval \((X,2X]\) with \(Y_*\le X\le Q^{a_0}\), choose
\[
 k=\left\lfloor\min\{X^{\gamma/2},\Lambda/(10^4\log X)\}\right\rfloor.
\]
For the model we allow any \(X\ge Y_*\) and take \(k=\lfloor X^{\gamma/2}\rfloor\). We claim that
\begin{equation}\label{eq:prime-sums}
 \sup_{I\subset(X,2X],\,\theta\in\mathbb R}
 \left|\sum_{p\in I}\frac{\chi(p)e(p\theta)}p\right|\ll X^{-1/2+\gamma/2}
\end{equation}
where \(I\) ranges over intervals, outside a set of probability at most
\[
 C X^4\left[\left(\frac{Ck}{X^\gamma}\right)^k
             +X^{(1-\gamma)k}Q^{-1/4}\right].
\]
For the model, replace \(\chi(p)\) by \(Y_p\) in \eqref{eq:prime-sums} and omit the second term in the exceptional probability bound.

For fixed \(I\) and \(\theta\), apply Hoeffding's inequality separately to the real and imaginary parts of the model sum. Both are sums of independent centered variables. Integrating the tail bound gives a \(2k\)-th moment of at most \((Ck/X)^k\). On the arithmetic side, \(\ov{\chi(p)}=\chi(p)^2\) and \((2X)^{2k}\le Q^{3/10^4}\), so the radical of every monomial in the moment expansion lies in the range of \eqref{eq:moment-transfer}. The sum of the absolute values of the coefficients is at most \((\sum_{X<p\le2X}1/p)^{2k}\le1\). Thus the cost of transferring the moment is \(O(Q^{-1/4})\).

There are \(O(X^2)\) possible sets of primes in \(I\). A phase grid of
spacing \(O(X^{-2})\) incurs an error \(O(X^{-1})\). Markov's inequality
and a union bound over intervals and grid points give the stated estimate.

For large \(Q\), both choices of \(k\) satisfy \(\gamma k\ge900\) and
\(k\log X\gg\min\{X^{\gamma/2}\log X,\Lambda\}\). Since
\(Ck/X^\gamma\le X^{-\gamma/3}\) and \(X\ge Y_*\),
\[
 X^4\left(\frac{Ck}{X^\gamma}\right)^k
 \le X^{-2}\exp\!\left(-\tfrac{\gamma}{4}k\log X\right)
 \le X^{-2}e^{-\Lambda^{\gamma/3}}.
\]
This is summable over all dyadic blocks. In the arithmetic case the
second term is \(O(Q^{-1/4+4a_0+10^{-4}})\) per block, since
\(k\log X\le10^{-4}\Lambda\). There are only \(O(\Lambda)\) such blocks,
so the total exceptional probability is \(\ll e^{-\Lambda^{\gamma/3}}\).

\subsection{From sums over primes to the distribution of the maximum}\label{sec:arithmetic}

\sub{Almost sure uniform convergence}
Write \(n=dp\) with \(p=P^+(n)\). For each \(d\), the condition \(p\ge P^+(d)\) and the restrictions on the length of the sum over \(n\) leave an interval of primes in each dyadic block. The phase is \(e(pd\alpha)\), so the uniformity in \(\theta\) in \eqref{eq:prime-sums} gives a total contribution bounded by
\[
 \ll\sum_{X=2^jY_*,\ j\ge0} X^{-1/2+\gamma/2}
              \sum_{P^+(d)\le2X}\frac1d
 \ll Y_*^{-1/2+\gamma/2}\log Y_*=o(\eta).
\]
For the random model, \eqref{eq:prime-sums} holds outside a summable sequence of exceptional sets on the dyadic blocks starting at \(2^j\). By Borel--Cantelli, almost surely the estimate holds on every sufficiently large block. Since the bound is uniform in the interval of primes, it also covers every intermediate cutoff. Thus \(\mathcal S_x(Y;\cdot)\) converges uniformly almost surely. Starting the blocks at \(Y_*\) and keeping the exceptional probability from \eqref{eq:prime-sums} proves the second estimate in \eqref{eq:finite-model}.

The ordinary Fourier partial sums have the same limit. Indeed, the same grouping on dyadic blocks gives, almost surely for all sufficiently large \(x\),
\[
 \sup_{N\ge1}\sup_{\alpha\in\mathbb R}
 \left|\sum_{\substack{n\le N\\P^+(n)>x}}
      \frac{Y(n)\sin(2\pi n\alpha)}{n}\right|
 \ll x^{-1/2+\gamma/2}\log x .
\]
For fixed \(x\) the \(x\)-smooth terms converge absolutely. Letting \(N\to\infty\) first on these terms and then \(x\to\infty\) proves the assertion.

\sub{The arithmetic approximation}
Omit the conductors \(q<\sqrt Q\), which account for a proportion \(O(Q^{-1/2})\) of the family. In the normalized Fourier expansion of Lamzouri and Nath~\cite[(2.1)--(2.2)]{LN}, truncate at \(Z=Q^{21/40}\). The normalized error is \(O(Q^{-1/40}\log Q)\). Since cubic characters are even, the two phases combine into a sine sum. The Gauss sum contributes a factor of modulus one after normalization, and complex conjugation does not affect the maximum.

Estimate \eqref{eq:prime-sums} treats \(n\le Q^{a_0}\). For the longer sums we may restore the \(Y_*\)-smooth terms. Together with the smooth tail beyond \(Z\), the cost is \(O((\log Y_*)e^{-a_0\Lambda/\log Y_*})\) by Rankin's trick. We now use the large sieve as in the proof of Proposition~10 of Dong and Wang~\DW. For \(Q^{a_0}\le N<Z\), fix \(k_0=\lceil3/a_0\rceil\). Lemma~3.3 of \LN{} gives
\[
 \sum_{\chi\in\F}\left|\sum_{N<n\le\min(2N,Z)}\frac{\chi(n)e(n\theta)}n\right|^{2k_0}
 \ll (Q^2+(2N)^{k_0})N^{-k_0+o(1)}=Q^{o(1)}.
\]
Indeed, the coefficients of the \(k_0\)-th power are bounded in modulus by \(d_{k_0}(n)/n\), where \(d_k\) is the \(k\)-fold divisor function. With mesh size \(1/(N\Lambda^4)\) and threshold \(\Lambda^{-3}\), the exceptional proportion over all blocks is at most \(Q^{-19/40+o(1)}\). The total error is \(O(\Lambda^{-2})\). Taking both signs of the phase proves the first estimate in \eqref{eq:finite-model} and hence Theorem~\ref{thm:limit}.\tinyend

\sub{From absolute to relative errors}
In terms of the upper tails, \eqref{eq:shift} reads
\[
 \PP(M_\infty>V+2\eta)-E_Q\le 1-F_Q(V)
       \le\PP(M_\infty>V-2\eta)+E_Q .
\]
When \(V\) grows, removing the shifts requires control of the probability
of an interval of length \(4\eta\). In Sections~\ref{sec:grouping}--\ref{sec:location}
we first locate the upper tail. In Section~\ref{sec:relative} we estimate
the interval probability for \(M_{Y_*}(Y)\) and transfer the estimate by
\eqref{eq:joint-law} and \eqref{eq:finite-model}.

\section{Auxiliary characters and truncated sums}\label{sec:grouping}

We first restrict the conductors and orders of the characters for which
the Euler product is large. For these characters we then compare the
full product with the largest truncated sum. The comparison will be
completed in Section~\ref{sec:critical}.

\subsection{Characters with large Euler products}\label{sec:largeproducts}

For comparison with \eqref{eq:inverse}, write \(R\to\infty\) for the prime cutoff and \(D=\log R\). Fix \(c_0>0\). Every odd primitive character with \(m\le D^7\) and \(K_\xi(R)\ge c_0P_R\) satisfies
\begin{equation}\label{eq:order-bounds}
 \sqrt{\frac{\log D}{\log_3 D}}\ll h_\xi\le m
       \ll\sqrt{\log D}\left(\frac{\log_2 D}{\log_3 D}\right)^{2\delta}.
\end{equation}
We follow the comparison in Dong~\cite[Lemma~3.1]{D}. Write \(H=\log D\).
Dong and Wang~\DW{} study conductors in \(Q<q\le2Q\). We use their
bounds for the finite products, which apply independently of the
family of characters. We cite the equation numbers of their PDF
(version~2). Taking the parameter \(e^R\) in \cite[(36)]{DW} and \(Y=R\) in \cite[(43)]{DW} gives
\[
 D^\beta H^{-1/4}(\log_2 H)^\delta
 \ll P_R\ll D^\beta H^{-1/4}(\log H)^\delta .
\]
If \(m>H^2\), then \cite[(16)]{DW} gives
\[
 K_\xi(R)\ll D^\beta (H+m^{1/16})^\delta/\sqrt m
     \ll D^\beta(H^{\delta-1}+H^{-1+\delta/8})=o(P_R).
\]
For \(m\le H^2\), retain \(h=\ord(\xi^3)\) in the proof of \cite[(43)]{DW}. More precisely, the Fourier expansion there gives
\[
 \sum_{m<p\le R}\frac{1-d(\xi(p))}{p}
 = (1-a_h)(H-\log_2 m)+O(1+h^{-2}\log m).
\]
The Fourier coefficients are real, even in \(j\) and \(O((1+|j|)^{-2})\).
Pairing \(j\) with \(-j\) combines the prime sums for \(\xi^{3j}\) and
\(\xi^{-3j}\) into twice the real part of the first. Thus \cite[(42)]{DW}
and absolute summability bound the total contribution of the nonreal
powers by \(O(1)\). The real nonprincipal powers occur at
\(j\equiv h/2\pmod h\). Their coefficients have total absolute value
\(O(h^{-2})\), and each prime sum is \(O(\log m)\) by the estimate
following \cite[(42)]{DW}. Since \eqref{eq:mean-projection} gives
\(\beta-a_h\gg h^{-2}\) and \(\log m=o(H)\), we obtain
\[
 \sum_{m<p\le R}\frac{1-d(\xi(p))}{p}
 \ge \delta(H-\log_2 m)+cH/h^2-O(1),\qquad c>0.
\]
For \(p\le m\), we use Mertens' product estimate. Omitting the primes dividing \(m\) contributes a factor of \(\varphi(m)/m\). It follows that
\[
 K_\xi(R)\ll D^\beta\,\frac{(\log m)^\delta}{\sqrt m}
               \exp(-cH/h^2).
\]
For \(K_\xi(R)\ge c_0P_R\) we already have \(m\le H^2\). Comparing
with the lower bound for \(P_R\) and retaining the factor
\((\log_2 H)^\delta\) gives
\[
 h\le m\ll_{c_0}\sqrt H
       \left(\frac{\log H}{\log_2 H}\right)^{2\delta}e^{-2cH/h^2}.
\]
Since \((\sqrt H/h)e^{-cH/h^2}\ll1\), it follows that
\(e^{cH/h^2}\ll_{c_0}(\log H/\log_2 H)^{2\delta}\).
Taking logarithms gives \(H/h^2\ll_{c_0}\log_2 H\), proving
\eqref{eq:order-bounds}. It also gives \(h\log h=o(H)\), so
\(Z_{h_\xi}=\exp(-o(\log D))\) uniformly for these characters. As \(K_\xi(R)=D^{\beta+o(1)}\) and \(\beta>4/5\), the absolute errors of order \(D^{4/5}\) in Section~\ref{sec:location} are \(o(K_\xi(R)Z_{h_\xi})\).

\subsection{The truncation lemma and the grouping of primes}\label{sec:truncation}

Let \(y\to\infty\), and allow the primitive odd auxiliary character \(\xi\bmod m\) to vary with \(y\). The estimates below hold along every sequence for which
\[
 m\le(\log y)^7,\qquad h=h_\xi\to\infty,\qquad h\log h=o(\log_2 y).
\]
For a completely multiplicative \(f\) with \(|f|\le1\), define the smooth sums
\[
 H_f(T;y)=\sum_{\substack{n\le T\\P^+(n)\le y}}\frac{f(n)}n,\quad
  G_f(y)=H_f(\infty;y).
\]
For the rest of this section and Section~\ref{sec:critical} let \(g\) be completely multiplicative, with \(g(p)\) either zero or a cube root of unity at every prime. We take
\[
 f=g\ov\xi,\qquad \rho=A_2(f(2)),\qquad a_T=\rho H_f(T;y)/E_\xi(y).
\]
Here \(T\) is the cutoff in the smooth sum. Write \(J=h\log h\), \(a=a_h\) and \(b=\pi/(3h)\).

\begin{truncation}
Under the preceding hypotheses, we have uniformly
\begin{equation}\label{eq:gain}
 \sup_{g,\,T\ge1}|a_T|-1
 =Z_h\left(1+O\!\left(\frac{\log h}{h}\right)\right).
\end{equation}
The lower bound holds even if \(g(p)\) is required to be a cube root of unity at every prime. Moreover, if \(|a_T|\ge 1-e^{-3J}\), then \(\log T/\log y\ge(3/2-o(1))h\).
\end{truncation}

We use this last bound at the end of Section~\ref{sec:relative} to sharpen the relative error.

\sub{Grouping the primes}
We adapt the grouping argument in \cite[(2.14)--(2.19)]{D} and track the truncation error. We use two groupings, first with \(L=h\) and then with \(L=\exp(10J)\). Set
\[
 z=y^{L^{-13}},\quad t_0=y^{L^{-3}},\quad
 u=\frac{\log T}{\log y}-L^{-8},\qquad c_z=\rho G_f(z)/E_\xi(y).
\]
Partition \((\log z,\log y]\) into intervals \(I=(v_I,w_I]\) of equal length between \(1/2\) and \(1\). Write
\[
 r_I=\log(w_I/v_I),\quad x_I=v_I/\log y,\quad
 B_I=\sum_{\log p\in I}\frac{f(p)}p .
\]
For both choices of \(L\) we have \(L=(\log y)^{o(1)}\) and \(\log L=o(h^2)\). Since \(\log z=(\log y)^{1-o(1)}\), we eventually have \(m\le(\log z)^8\). The Siegel--Walfisz theorem and partial summation give, for each reduced residue class \(c\bmod m\),
\[
 \sum_{\substack{\log p\in I\\p\equiv c\bmod m}}p^{-1}
 =r_I/\varphi(m)+O(v_I^{-12}).
\]
Summing over at most \(m\le v_I^8\) classes gives an error of \(O(v_I^{-4})\) per interval and \(O((\log z)^{-3})\) in total. By \eqref{eq:mean-projection}, allowing \(O(1/z)\) for higher prime powers in the logarithm, we obtain
\[
 E_\xi(y)/E_\xi(z)=L^{13a}(1+O((\log z)^{-3})).
\]

By \cite[Lemma~5]{DW}, we have \(|H_f(U;v)|\ll E_\xi(v)\) uniformly for \(U\ge1\) and \(v\ge3\). Indeed, local maximization and the monotonicity of \(E_\xi\) bound the supremum in that lemma. Applying the same residue class estimate to \(E_\xi(y)/E_\xi(t_0)\) gives \(|a_T|\ll L^{-3a}\) for \(T\le t_0\). For \(T>t_0\) we claim that
\begin{equation}\label{eq:grouping}
 a_T=c_z\sum_{\sum x_I n_I\le u}\prod_I\frac{B_I^{n_I}}{n_I!}
                   +O(L^{-2}),\qquad n_I\in\mathbb Z_{\ge0}.
\end{equation}
This also holds for \(T=\infty\). We prove \eqref{eq:grouping} in Section~\ref{sec:groupingerror} and derive the qualitative estimate needed in Section~\ref{sec:relative} from the first grouping in Section~\ref{sec:firstgroup}.

\subsection{Tails of smooth sums and the grouping error}\label{sec:groupingerror}

\sub{A tail estimate for arbitrary smoothness bounds}
For \(v\ge3\) and \(t>0\), write
\[
 R_j(t;v)=\sum_{\substack{n>t\\P^+(n)\le v}}\frac{f(n)(\log n)^j}{n}
 \quad(j=0,1).
\]
By \cite[Lemma~5]{DW} and the bound for the full product, \(|R_0(t;v)|\ll E_\xi(v)\), including when \(t<1\). Expanding \(\log n=\sum_{p^k\mid n}\log p\) and using absolute convergence and complete multiplicativity, we obtain
\[
 R_1(t;v)=\sum_{p\le v}\sum_{k\ge1}
   \frac{f(p)^k\log p}{p^k}R_0(t/p^k;v)\ll E_\xi(v)\log v.
\]
Partial summation for \(t>1\) gives
\[
 \begin{aligned}
 |G_f(v)-H_f(t;v)|
 &\le \frac{|R_1(t;v)|}{\log t}
     +\int_t^\infty\frac{|R_1(w;v)|}{w\log^2w}\,dw\\
 &\ll E_\xi(v)\frac{\log v}{\log t}.
 \end{aligned}
\]
This estimate requires no assumption of near optimality. We use it here with \(v=z\) and in Section~\ref{sec:relative} with \(v=y\).

\sub{Proof of the grouping formula}
Factor \(n=cd\), where \(c\) is \(z\)-smooth and all prime factors of \(d\) lie in \((z,y]\). For such \(d\) we have
\[
 \sum_d d^{-1}\ll L^{13},\qquad
 \sum_{s<\log d\le s+t}d^{-1}\ll L^{13}(1+t)/s\quad(s>0).
\]
The first bound follows from Mertens' product formula. For the second, insert the factor \((\log d)/s\), expand \(\log d\) as a sum over prime powers and sum over the remaining factor. For each value of that factor we use
\(\sup_{w>0}\sum_{w<p^k\le we^t}(\log p)/p^k\ll1+t\), by Mertens' estimate for \(k=1\) and absolute convergence for \(k\ge2\).

First suppose \(t_0<T<\infty\), and set \(s=u\log y\gg L^{-3}\log y\) and \(t=L^{-8}\log y\), so that \(s+t=\log T\). If \(\log d\le s\), then \(\log(T/d)\ge t\). Extending the inner sum over \(c\) to all \(z\)-smooth integers incurs a total error
\[
 \ll L^{13}E_\xi(z)\frac{\log z}{t}=L^8E_\xi(z).
\]
For \(s<\log d\le s+t\), Lemma~5 of \DW{} and the interval bound above give a contribution of size
\(\ll E_\xi(z)L^{13}(1+t)/s\ll E_\xi(z)(L^8+L^{16}/\log y)\).

Represent \(d\) by ordered tuples of primes and divide by the factorial of the tuple length. This multiplies the weight of \(d\) by \(\prod_{p^j\parallel d}1/j!\). Only integers divisible by a prime square are affected, and their total harmonic weight is at most
\[
 \sum_{z<p\le y}\frac1{p^2}\sum_d\frac1d\ll L^{13}/z.
\]
Writing \(S=\sum_{z<p\le y}1/p=O(\log L)\), the absolute contribution from tuples of length greater than \(L^2\), before multiplication by the inner sum, is at most
\[
 \sum_{k>L^2}\frac{S^k}{k!}
 \le \exp(-2L^2+e^2S)\ll e^{-L^2}.
\]
For the remaining tuples round each \(\log p\) down to \(v_I\). The rounded cutoff includes all the original tuples and adds only terms with \(s<\log d\le s+L^2\), whose harmonic weight is
\[
 \ll L^{13}(1+L^2)/s\ll L^{18}/\log y .
\]
The bound for tuples of length greater than \(L^2\) is independent of
the cutoff, so restoring them after rounding costs \(O(e^{-L^2})\)
before multiplication by the inner sum. For fixed multiplicities \(n_I\),
the multinomial formula gives the weight \(\prod_I B_I^{n_I}/n_I!\).
Using \(E_\xi(z)/E_\xi(y)\asymp L^{-13a}\), we obtain a total normalized error
\[
 \ll L^{8-13a}+\frac{L^{18-13a}}{\log y}
       +\frac{L^{13-13a}}{z}+e^{-L^2}\ll L^{-2}.
\]
Indeed \(a\to\beta\), \(13\beta>10\), and \(L=(\log y)^{o(1)}\) for both groupings. For \(T=\infty\) the inner sum is already complete and there is no boundary contribution. This proves \eqref{eq:grouping}.

\subsection{The full product and the first grouping}\label{sec:firstgroup}

\sub{A uniform bound and the length of the cutoff}
We first bound the projections for both groupings. For any rotation, the mean over the reduced residue classes \(c\bmod m\) of the largest real part of the rotated values \(\zeta\ov{\xi(c)}\), \(\zeta^3=1\), is at most \(a\sec b=\beta+O(h^{-2})\). Indeed, by symmetry we may reduce the angle of rotation to \(|s|\le b\). Summing a geometric progression then gives the mean
\(a\cos s+\sin(\pi/3)|\sin s|/h\). In each interval choose the rotation making the sum real and nonnegative. The Siegel--Walfisz estimate gives
\[
 |B_I|\le b_I^*:=a\sec b\,r_I+C v_I^{-4}.
\]
The bound also allows \(g(p)=0\), since the maximal projection is at least \(1/2\). From \(\rho |G_f(z)|\le E_\xi(z)\) we deduce
\[
 |c_z|\exp\!\left(\sum_I b_I^*\right)
 \le \exp\{13a(\sec b-1)\log L+O((\log z)^{-3})\}.
\]
Now take \(L=h\). Let the \(N_I^*\) be independent Poisson variables of means \(b_I^*\). Taking absolute values term by term in \eqref{eq:grouping} gives, for \(T>t_0\),
\[
 |a_T|\le(1+O(\log h/h^2))\,
 \PP\!\left(\sum_I x_I N_I^*\le u\right)+O(h^{-2}).
\]
Together with the estimate for \(T\le t_0\), this bounds \(|a_T|\) by \(1+O(\log h/h^2)\) uniformly in \(T\).

\begin{corollary}
If \(|a_T|\ge1-o(1)\), then \(\log T/\log y\to\infty\).
\end{corollary}

Indeed, the case \(T\le t_0\) is already excluded. Suppose \(u\le B\) along a subsequence, with \(B>0\) fixed. We have
\[
 \sum_{x_I>1/2} b_I^*\longrightarrow\beta\log 2>0.
\]
Hence the probability that \(\sum_{x_I>1/2}N_I^*>2B\) is bounded below by a positive constant. On that event \(\sum x_IN_I^*>u\), contradicting near optimality. The argument applies to every sequence satisfying the hypotheses, so the conclusion is uniform whenever the \(o(1)\) in the hypothesis is uniform.\tinyend

\sub{The deficit of the full product}
Assume further that some cutoff \(T\) satisfies \(|a_T|\ge1-e^{-3J}\). The sum of the absolute values of all terms in the full series in \eqref{eq:grouping}, including the factor \(|c_z|\), is at most \(1+O(\log h/h^2)\). By \eqref{eq:grouping} the retained terms have total absolute value at least \(1-e^{-3J}-O(h^{-2})\). The omitted terms therefore have total absolute value \(O(\log h/h^2)\). Comparing with \(T=\infty\) and using \(|a_\infty|\le1\) gives
\begin{equation}\label{eq:deficit}
 d=-\log|a_\infty|\ge0,\qquad d\ll \log h/h^2 .
\end{equation}
For the second grouping we need only \eqref{eq:deficit} for the original vector of prime values. Once we fix this vector, we may vary the cutoff freely.

\subsection{Local deficits and the arguments of the interval sums}\label{sec:localdeficits}
Take \(L=e^{10J}\) and redefine \(z,t_0,u\) and the intervals accordingly. Fix any vector satisfying \eqref{eq:deficit}, including the case \(d=0\).

\sub{A comparison vector on a finite interval}
Restrict the following replacements to \(z<p\le y\). Replace \(g(p)\) by a cube root of unity maximizing \(\R(g(p)\ov{\xi(p)})\). In case of a tie retain the original value whenever it is a maximizer. Let \(\mathcal E\) be the set of primes at which the value changes. We have \(p>z>m\) for all sufficiently large \(y\). The quantities \(B_I\), \(a_\infty\) and \(d\) always refer to the original vector.

Suppose first that the original value has modulus one. Let \(\theta\in[-\pi/3,\pi/3]\) be the argument of the optimal twist. The gap between the two largest projections is \(\sqrt3\sin(\pi/3-|\theta|)\). Since \(\xi(p)^3\) is an \(h\)th root of unity and \(h\) is even, we have \(\pi/3-|\theta|\ge 2\pi/(3h)\) unless there is a tie. In a tie only the third root can be replaced, and its deficit is \(3/2\). Thus each change increases the real part by at least \(c/h\). For a real part \(s\),
\[
 \frac{d}{ds}\left(-\frac12\log(1-2s/p+p^{-2})\right)
 =\frac{1}{p(1-2s/p+p^{-2})}\gg \frac1p.
\]
If the original value is zero, the logarithm of its local factor is zero, while the logarithm of the new factor is at least
\[
 \frac{d(\xi(p))}{p}-\frac{1}{2p^2}\ge\frac1{4p}.
\]
Here \(d(\cdot)\) denotes the projection function preceding \eqref{eq:mean-projection}. The deficit \(d\) of the full product is the sum of the nonnegative local deficits over \(p\le y\), with the factor \(A_2\) included at the prime \(2\). Consequently,
\[
 \sum_{p\in\mathcal E}\frac1p\ll hd.
\]

\sub{The ideal coefficients}
For classes with a unique maximizer, the corresponding imaginary parts cancel in conjugate pairs. Ties occur in a proportion \(1/h\) of the classes, with a choice of imaginary part \(\pm\sqrt3/2\). By the residue class estimate in Section~\ref{sec:truncation} and the identity \(\sin(\pi/3)/h=a\tan b\), there are real \(t_I\) such that
\begin{equation}\label{eq:ideal}
 B_I^0=\lambda_I(1+i t_I),\quad \lambda_I=a r_I,\quad
 |t_I|\le\tan b,\qquad
 \sum_I|B_I-B_I^0|\ll hd+e^{-20J}.
\end{equation}
Indeed, divide the imaginary part of the modified sum in each interval by \(\lambda_I\) and project the quotient onto \([-\tan b,\tan b]\). The error in the real part and the amount discarded from the imaginary part are both \(O(v_I^{-4})\) per interval, hence \(O((\log z)^{-3})=O(e^{-20J})\) in total. When the positive imaginary part is chosen at every tie, we may take \(t_I=\tan b\) for all \(I\). Together with the bound for \(\sum_{p\in\mathcal E}1/p\), this proves \eqref{eq:ideal}.

\subsection{The complex tail of the truncated series}\label{sec:complextail}
For a complex vector \(B=(B_I)\), define the normalized tail
\[
 \mathcal T_B(u)=e^{-\sum B_I}
           \sum_{\sum x_In_I>u}\prod_I\frac{B_I^{n_I}}{n_I!}.
\]
Let \(N_I\) be independent Poisson variables of means \(\lambda_I\), and write \(X_0=\sum x_I N_I\) and \(p(u)=\PP(X_0>u)\). Under \eqref{eq:deficit} we claim that, uniformly for every cutoff \(T>t_0\) of the same vector,
\begin{equation}\label{eq:tail}
 a_T=a_\infty(1-\mathcal T_B(u))+O(e^{-20J}).
\end{equation}
We have \(\sum_I\lambda_I=13a\log L=O(J)\). Every point \(B'\) on the segment from \(B^0\) to \(B\) satisfies
\[
 |B'_I|\le (1+C/h^2)\lambda_I,\qquad
 \sum_I(\lambda_I-\R B'_I)=o(1).
\]
The first bound follows from the rotation estimate of Section~\ref{sec:firstgroup} and \(r_I\asymp v_I^{-1}\), and the second follows from \eqref{eq:deficit}--\eqref{eq:ideal}. Comparing the absolute values of the summands with the Poisson probabilities costs a factor of at most \(\exp(O(J/h^2)+o(1))\) on \(\sum N_I\le C_1J\). On the complement we use the exponential moment bound
\[
 \E\!\left[(1+C/h^2)^{\sum N_I}\ind_{\sum N_I>C_1J}\right]
 \le\exp\{-C_1J+O(J)\}\ll e^{-20J},
\]
where \(C_1\) is sufficiently large. Hence \(|\mathcal T_{B'}(v)|\le(1+o(1))p(v)+O(e^{-20J})\) uniformly in \(v\). Applying \eqref{eq:grouping} at \(T\) and at \(\infty\) gives
\[
 \begin{aligned}
 a_T&=c_z e^{\sum B_I}(1-\mathcal T_B(u))+O(e^{-20J}),\\
 c_z e^{\sum B_I}&=a_\infty+O(e^{-20J}).
 \end{aligned}
\]
Substitution proves \eqref{eq:tail}. Changing the cutoff affects only \(u\), so all these estimates remain valid.

\sub{Separating the deficit of the full product}
Direct differentiation gives \(\partial_{B_I}\mathcal T_B(u)=\mathcal T_B(u-x_I)-\mathcal T_B(u)\). Hence
\begin{equation}\label{eq:tail-error}
 |\mathcal T_B(u)-\mathcal T_{B^0}(u)|
 \ll hd\,p(u-1)+e^{-19J}
 =o(p(u))+o(d)+O(e^{-19J}).
\end{equation}
For the first bound, integrate along the segment and use \eqref{eq:ideal},
\(x_I\le1\) and the monotonicity of \(p\). For the second, the Poisson
variable \(N_+=\sum_{x_I>1/2}N_I\) has mean \(\sum_{x_I>1/2}\lambda_I\asymp1\).
The Poisson probability formula gives
\[
 \E[N_+(N_+-1)\ind_{X_0>u}]
 =\sum_{x_I,x_{I'}>1/2}\lambda_I\lambda_{I'}p(u-x_I-x_{I'})
 \gg p(u-1).
\]
On the diagonal the factor \(N_I(N_I-1)\) removes two points in the same interval. Every pair adds strictly more than one to \(X_0\). Splitting at \(N_+=(\log h)^2\) bounds the expectation by
\((\log h)^4p(u)+O(h^{-10})\), since \(N_+\) has bounded exponential moments of every fixed order. Thus \eqref{eq:deficit} gives
\[
 hd\,p(u-1)\ll \frac{(\log h)^5}{h}p(u)+h^{-9}d .
\]
We retain the first bound in \eqref{eq:tail-error} for the more precise calculation in Section~\ref{sec:optimization}.

\sub{The phase of the ideal tail}
Expanding the Poisson probabilities gives
\begin{equation}\label{eq:poisson}
 \mathcal T_{B^0}(u)=\E\!\left[\ind_{X_0>u}
 e^{-i\sum\lambda_I t_I}\prod_I(1+i t_I)^{N_I}\right].
\end{equation}
On \(\sum N_I\le C_1J\) the product has modulus \(1+O(J/h^2)\). Even after weighting by this modulus, the complement contributes \(O(e^{-20J})\). We next estimate the variation of the argument on the tail event.

\section{The critical cutoff and the size of the correction}\label{sec:critical}

The phase in \eqref{eq:poisson} determines whether removing the tail
increases the modulus of the sum. We first locate the range in which
the real part can change sign. We then use Fourier inversion to
determine the optimal cutoff within that range.

For \(0\le u\le2h\), choose \(\tau>0\) so that
\[
 \sum_I x_I\lambda_I e^{\tau x_I}=u+10\sqrt{u+1}+100 .
\]
Such a \(\tau\) exists since \(\sum x_I\lambda_I=a+o(1)\ll1\). Under the tilted law \(\PP_\tau\) the variables remain independent and Poisson, with means \(\lambda_I e^{\tau x_I}\). Since \(x_I\le1\), the variance of \(X_0\) is at most its displayed mean. Chebyshev's inequality gives
\(\PP_\tau(u<X_0\le u+C\sqrt{u+1})\ge1/2\).
Since \(\sum_{x_I\ge1-1/\log h}\lambda_I\asymp1/\log h\), we obtain
\begin{equation}\label{eq:tilt}
 \tau\le\log h+O(\log_2 h),\qquad
 \sum_I\lambda_I(e^{\tau x_I}-1)=u+o(h).
\end{equation}
For the second estimate, bound the contribution from \(x_I\le1-1/\sqrt{\log h}\) by
\(\tau e^{\tau(1-1/\sqrt{\log h})}\sum x_I\lambda_I=o(h)\).
On the remaining intervals use \(x_I=1+o(1)\) and the fact that the tilted mean of \(X_0\) is \(O(h)\).

Under \(\PP_\tau\), take the phase of the weight in \eqref{eq:poisson} to be
\(\Theta=\sum_I(N_I\arctan t_I-\lambda_I t_I)\).
Since \(\arctan t=t+O(|t|^3)\),
\[
 \E_\tau\Theta=\sum_I\lambda_I(e^{\tau x_I}-1)\arctan t_I+O(J/h^3).
\]
Thus \eqref{eq:tilt} gives \(|\E_\tau\Theta|\le\pi u/(3h)+o(1)\), with \(\E_\tau\Theta=\pi u/(3h)+o(1)\) when all \(t_I=\tan b\). Since \(|\arctan t_I|\ll1/h\) and \(\sum_I\lambda_I e^{\tau x_I}=O(J)\), for \(|s|\le c h\) we have
\[
 \log\E_\tau e^{s(\Theta-\E_\tau\Theta)}
 =\sum_I\lambda_I e^{\tau x_I}(e^{s\arctan t_I}-1-s\arctan t_I)
 \le C s^2(\log h)/h .
\]
For fixed \(\eta>0\), taking \(s=\pm\eta h/(2C\log h)\) yields
\[
 \PP_\tau(|\Theta-\E_\tau\Theta|>\eta)
 \le 2\exp\big(-\eta^2h/(4C\log h)\big).
\]
Returning to the original law and conditioning on \(X_0>u\) increases this bound by a factor of at most \(2\exp(C\tau\sqrt{u+1})\), which leaves a bound of \(o(1)\) since \(\tau\sqrt{u+1}=O(\sqrt h\log h)=o(h/\log h)\). Indeed, the density of the original law relative to the tilted law is proportional to \(e^{-\tau X_0}\), and we can restrict the denominator to the interval in Chebyshev's inequality above. The same interval gives
\[
 p(u)\ge\tfrac12\exp[-\tau(u+C\sqrt{u+1})]\ge e^{-2J-o(J)}.
\]
On \(\sum N_I\le C_1J\) the modulus of the product in \eqref{eq:poisson} is \(1+o(1)\). By Section~\ref{sec:complextail} the weighted mass of the complement is \(O(e^{-20J})=o(p(u))\). It follows that \(\mathcal T_{B^0}(u)/p(u)=e^{i\E_\tau\Theta}+o(1)\) uniformly throughout this range of \(u\).

\sub{Reduction to the critical range}
Suppose \(|a_T|\ge1-e^{-3J}\), so that \eqref{eq:deficit} holds by the first grouping. If \(u\le(3/2-\epsilon)h\) for fixed \(\epsilon>0\), the real part of the ideal tail is at least \(c_\epsilon p(u)\). When \(u\to\infty\), we have \(p(u)=o(1)\) since \(\E X_0\ll1\). Thus \eqref{eq:tail}--\eqref{eq:poisson} give
\[
 |a_T|\le1-c'_\epsilon p(u)-d/2+O(e^{-19J}).
\]
Since \(p(u)\ge e^{-2J-o(J)}\), this contradicts the assumed lower bound for \(|a_T|\). Bounded \(u\) is already excluded by the corollary in Section~\ref{sec:firstgroup}. This proves the one-sided bound \(\log T/\log y\ge(3/2-o(1))h\). If \(u>2h\), take \(\tau=\log h\) in the exponential moment bound and use \(e^{\tau x}-1\le x(e^\tau-1)\) for \(0\le x\le1\) to get \(p(u)\le\exp(-2J+O(h))\). Thus only the range \(h\le u\le2h\) requires a precise estimate of the maximal excess.

\subsection{Local inversion in the critical range}\label{sec:inversion}
We now choose \(\tau=\tau(u)>0\) by the exact saddle-point equation \(C'(\tau)=u\) of Section~\ref{sec:correction}, dropping the extra margin used for Chebyshev's inequality. Write
\[
 K(s)=\sum_I\lambda_I(e^{s x_I}-1),\qquad
 B(s)=\sum_I\lambda_I t_I(e^{s x_I}-1),\qquad
 \mu_I=\lambda_I e^{\tau x_I}.
\]
The notation \(K\) is local to the proof of the truncation lemma. The identity \(C'(t)=a(e^t-1)/t\) and integration by parts in \(C\) give
\[
 \tau=\log h+\log_2 h+O(1),\quad
 C(\tau)=u(1+1/\tau+O(\tau^{-2})),\quad
 C^{(j)}(\tau)=u(1+O_j(1/\tau))\quad(j\ge1).
\]
For each fixed \(j\ge0\), we have \(K^{(j)}(\tau)=C^{(j)}(\tau)+O_j(e^{-20J})\). Indeed, the omitted integral over \(0<x<L^{-13}\) and the errors from using left endpoints contribute in total
\(\ll_j(1+\tau)e^\tau(L^{-13}+J/\log y)\). Replacing \(1+\tau\) by \(1+\tau+|v|\) in this bound shows that the error remains negligible at \(\tau+iv\) for \(|v|\le h^7\). Also, \(|B^{(j)}(\tau)|\ll_j1\).

Under the tilted law with independent Poisson variables of means \(\mu_I\), put
\[
 X=X_0-u,\quad W=e^{-i\sum\lambda_I t_I}\prod_I(1+i t_I)^{N_I},
 \qquad k(X)=e^{-\tau X}\ind_{X>0}.
\]
By \eqref{eq:poisson}, \(\mathcal T_{B^0}(u)=e^{K(\tau)-\tau u}\E_\tau[Wk(X)]\). Removing \(W\) from the right-hand side gives \(p(u)\). With \(\phi(v)=\E_\tau e^{ivX}\), we have
\[
 \E_\tau[W e^{ivX}]=\phi(v)e^{iB(\tau+iv)},\qquad
 |\phi(v)|=\exp\left\{-\sum_I\mu_I(1-\cos(vx_I))\right\}.
\]

\sub{Large frequencies and the discontinuity at zero}
For \(|v|\le1\), the inequality \(1-\cos(vx)\gg v^2x^2\) gives \(|\phi(v)|\le e^{-chv^2}\). For \(1\le|v|\le h^7\), restrict the sum in the exponent to \(1-1/\tau\le x_I\le1\). There \(e^{\tau x}\asymp h\tau\). Since \(\lambda_I=a\int_{v_I/\log y}^{w_I/\log y}dx/x\), replacing this sum by the corresponding integral costs
\[
 O\!\left(\frac{e^\tau(1+\tau+h^7)}{\log y}\right)=o(1).
\]
This follows by bounding the derivative of \(e^{\tau x}(1-\cos(vx))\) on intervals of length at most \(1/\log y\) and including the interval that meets the lower endpoint. The mean of \(1-\cos(vx)\) over the full range of integration is at least
\(1-|\sin(v/(2\tau))/(v/(2\tau))|\gg\min(v^2/\tau^2,1)\). Hence \(|\phi(v)|\le e^{-ch/\tau^2}\).
Both weighted transforms, with weights \(W\) and \(|W|\), are \(O(|\phi(v)|^{1/2})\). For \(W\) use
\(|t\sin w|\le(1-\cos w)/2+O(t^2)\) and \(\sum\mu_I t_I^2\ll J/h^2\). Weighting by \(|W|\) gives Poisson means \(\mu_I\sqrt{1+t_I^2}\) and total mass \(1+o(1)\).

Convolve \(k\) with a centered Gaussian density of standard deviation \(h^{-6}\). For \(|X|>h^{-5}\) the pointwise error is \(O(\tau h^{-6}+e^{-ch^2})\). On the remaining interval it is \(O(e^{-h^{10}X^2/2})\). Gaussian inversion gives
\[
 \begin{aligned}
 \E_\tau[|W|\ind_{|X|\le h^{-5}}]
 &\ll h^{-5}\int_{\mathbb R}e^{-v^2/(2h^{10})}
               |\E_\tau[|W|e^{ivX}]|\,dv\\
 &\ll h^{-5}/\sqrt h.
 \end{aligned}
\]
In the last step we used the preceding transform bounds on \(|v|\le h^7\) and Gaussian decay outside this range. The same estimate holds without the weight. The smoothing error is therefore \(o(h^{-3})\), including the contribution of any atom at the threshold.

\subsection{Three terms in the phase correction}\label{sec:phase}
The Gaussian convolution contributes the multiplier \(e^{-v^2/(2h^{12})}\) in Fourier inversion. By the estimates in Section~\ref{sec:inversion}, we may restrict to \(|v|\le h^{-2/5}\) and replace the multiplier there by one. Thus
\[
 \E_\tau[Wk(X)]
 =\frac1{2\pi}\int_{|v|\le h^{-2/5}}\frac{\phi(v)e^{i B(\tau+iv)}}{\tau+iv}\,dv
 +o(h^{-3}).
\]
Write \(A=C''(\tau)\), \(C_3=C'''(\tau)\) and \(B_j=B^{(j)}(\tau)\).
For \(|v|\le h^{-2/5}\), put
\[
 G(v)=e^{Av^2/2}\phi(v)\frac{\tau}{\tau+iv},\qquad
 H(v)=e^{i(B(\tau+iv)-B(\tau))}-1.
\]
We will integrate \(G\) and \(GH\) against the same centered Gaussian.
Use subscripts \({\rm e}\) and \({\rm o}\) for the even and odd parts
in \(v\). To bound the remainders, write \(r=|v|+h|v|^3\), which is
\(O(h^{-1/5})\) on this interval.

Take the logarithm of \(G\) given by
\[
 K(\tau+iv)-K(\tau)-ivu+Av^2/2-\log(1+iv/\tau).
\]
By Section~\ref{sec:inversion}, \(K'(\tau)-u\) and \(K''(\tau)-A\)
are \(O(e^{-20J})\). For real \(t\) and each fixed \(j\ge1\),
\[
 |K^{(j)}(\tau+it)|\le\sum_I\mu_I x_I^j\ll h,\qquad
 |B^{(j)}(\tau+it)|\le\sum_I\mu_I |t_I|x_I^j\ll1 .
\]
The even part of the logarithm is \(O(v^2+hv^4+e^{-19J})\).
Its odd part is \(-i(v/\tau+C_3v^3/6)\) up to
\(O(|v|^3+h|v|^5+e^{-19J})\). Exponentiating and expanding \(H\)
through degree three therefore gives
\[
 \begin{aligned}
 G_{\rm e}(v)&=1+O(r^2+e^{-19J}),&
 G_{\rm o}(v)&=-i(v/\tau+C_3v^3/6)+O(r^3+e^{-19J}),\\
 H_{\rm e}(v)&=(B_1^2-iB_2)v^2/2+O(v^4),&
 H_{\rm o}(v)&=-B_1v+O(|v|^3).
 \end{aligned}
\]
Since \(A\asymp h\), the Gaussian averages of \(r^2\) and \(r^4\)
for variance \(1/A\) are \(O(h^{-1})\) and \(O(h^{-2})\),
respectively. Extending the integrals of these bounds and of the
polynomial terms to the full line costs an exponentially small error.
The unweighted integral uses only \(G_{\rm e}\), so
\[
 p(u)=\frac{e^{-I(u)}}{\tau\sqrt{2\pi A}}\bigl(1+O(1/h)\bigr).
\]

To compute \(e^{-iB(\tau)}\mathcal T_{B^0}(u)-p(u)\), the factor
after removing the Gaussian is \(GH\). Its even part is
\[
 \begin{aligned}
 G_{\rm e}H_{\rm e}+G_{\rm o}H_{\rm o}
 &=\left(\frac{B_1^2-iB_2}{2}+\frac{iB_1}{\tau}\right)v^2
    +\frac{iB_1C_3}{6}v^4+O(r^4+e^{-19J}).
 \end{aligned}
\]
The fourth-degree term comes from the product of the two odd parts.
Using the Gaussian moments \(1/A\) and \(3/A^2\) and dividing by the
unweighted integral gives
\begin{equation}\label{eq:phase}
 \frac{\mathcal T_{B^0}(u)}{p(u)}
 =e^{iB(\tau)}\left\{1+\frac{B_1^2}{2A}
   +i\left(\frac{B_1}{\tau A}+\frac{B_1 C_3}{2A^2}-\frac{B_2}{2A}\right)
   +O(h^{-2})\right\}.
\end{equation}
Indeed, the relative \(O(1/h)\) error in the denominator multiplies a
term of order at most \(1/h\) after subtraction. The smoothing error
\(o(h^{-3})\), divided by \(\E_\tau k(X)\asymp(\tau\sqrt h)^{-1}\),
is \(o(h^{-2})\).

\sub{Maximizing the phase}
Define the real phase
\[
 \theta=B(\tau)+\frac{B_1}{\tau A}
                +\frac{B_1 C_3}{2A^2}-\frac{B_2}{2A}.
\]
This phase is linear in the \(t_I\). The coefficient of \(t_I\) is
\[
 \mu_I\left(1-e^{-\tau x_I}+
       \frac{x_I}{\tau A}+\frac{x_I C_3}{2A^2}-\frac{x_I^2}{2A}\right)
      \asymp\lambda_I(e^{\tau x_I}-1)>0.
\]
Indeed, \(1-e^{-\tau x}\ge(1-e^{-\tau})x\) for \(0\le x\le1\).
Thus \(|\theta|\) is maximized by taking all \(t_I=\tan b\) or all
\(t_I=-\tan b\). Substituting either choice and using Section~\ref{sec:inversion} gives
\[
 |\theta|\le\Psi_h(u)+O(e^{-19J}).
\]
We attain the two extremes by making the same choice of sign at every
tie for \(z<p\le y\). Using \(d\tau/du=1/A\), we find that
\(\Psi_h'(u)=\tan b\{u/A+O(1/h)\}\asymp1/h\) and \(\Psi_h''(u)\ll h^{-2}\). The endpoint values \(\Psi_h(h)\) and \(\Psi_h(2h)\) tend to \(\pi/3\) and \(2\pi/3\), respectively. This proves that the number \(u_h\) defined in Section~\ref{sec:correction} exists and is unique.

\subsection{Proof of the truncation lemma and the size of the correction}\label{sec:optimization}
The identity \(\Psi_h(u_h)=\pi/2\) and the integral estimates of Section~\ref{sec:inversion} give \(C(\tau_h)=3h/2+O(1)\). Using \(C'(\tau_h)=a(e^{\tau_h}-1)/\tau_h=u_h\) and \(-\log Z_h=I(u_h)+O(\log h)\), we obtain
\[
 \begin{aligned}
 u_h&=\tfrac32h\{1-1/\tau_h+O(\tau_h^{-2})\},\\
 \tau_h&=\log h+\log_2 h+\log(3/(2\beta))+o(1),\\
 -\log Z_h&=\tfrac32h\{\log h+\log_2 h+\log(3/(2\beta))-2+o(1)\}.
 \end{aligned}
\]
\sub{An estimate valid for every vector with small deficit}
Assume only \eqref{eq:deficit} and \(h\le u\le2h\).
The exponential moment bound with parameter \(\log h\) gives
\(p(u-1)\le\exp(-J+O(h))\). Since
\(\mathcal T_{B^0}(u)=O(p(u))\), equations
\eqref{eq:tail} and \eqref{eq:tail-error} yield
\[
 |a_T|=e^{-d}\{1-\R\mathcal T_{B^0}(u)+O(p(u)^2)\}
              +O(hd\,p(u-1)+e^{-19J}).
\]
Now \(h p(u-1)=o(1)\) and
\((1-e^{-d})(1-\R\mathcal T_{B^0}(u))\ge(1-o(1))d\).
We can therefore retain half the deficit. In \eqref{eq:phase},
incorporating the imaginary correction into \(\theta\) costs
\(O(h^{-2})\) inside the braces, and \(p(u)^2=o(p(u)h^{-2})\).
Consequently
\begin{equation}\label{eq:excess}
 |a_T|-1\le -d/2-p(u)\left(1+\frac{B_1^2}{2A}\right)\cos\theta
            +O\big(p(u)h^{-2}+e^{-19J}\big).
\end{equation}
For \(d=0\) this holds with equality up to the indicated error.
In particular, no lower bound on \(|a_T|\) at the chosen cutoff is
needed to apply \eqref{eq:excess}.

\sub{The maximizing cutoff}
Put \(w=\tau_h(u-u_h)\). Uniformly for \(w\) in a fixed bounded
interval, \(I'(u)=\tau\), \(I''(u)=1/A\) and
\(\Psi_h''(u)\ll h^{-2}\) give
\[
 \begin{aligned}
 I(u)&=I(u_h)+w+O(1/(h\tau_h^2)),\\
 -\cos\Psi_h(u)&=\Psi_h'(u_h)w/\tau_h+O(1/(h^2\tau_h^2)).
 \end{aligned}
\]
Since \(d\tau/du=1/A\) and \(dA/du=C_3/A=O(1)\),
the tail estimate in Section~\ref{sec:phase} yields
\[
 p(u)=p(u_h)e^{-w}(1+O(1/h)),\qquad
 p(u_h)\frac{\Psi_h'(u_h)}{\tau_h}=eZ_h(1+O(1/h)).
\]
We have \(|\theta|\le\Psi_h(u)+O(e^{-19J})<\pi\), so
\(-\cos\theta\le-\cos\Psi_h(u)+O(e^{-19J})\).
Since \(\Psi_h'(u_h)\asymp1/h\), we have \(p(u)h^{-2}\ll Z_h\tau_h/h\).
Also \(e^{-19J}=o(Z_h/h^2)\) by the expansion of \(-\log Z_h\).
Substituting in \eqref{eq:excess} gives
\[
 |a_T|-1\le Z_h\left\{w e^{1-w}+O\!\left(\frac{\log h}{h}\right)\right\}-d/2 .
\]
For the lower bound take a cube root maximizing every local factor,
choosing the positive imaginary part at each tie for \(z<p\le y\).
Then \(d=0\) and \(\theta=\Psi_h(u)+O(e^{-19J})\), so the last
estimate is an equality up to its error. Set \(w=1\) and
\(T=y^{u+L^{-8}}\) with \(L=e^{10J}\). This gives the asserted
lower bound independently of the upper bound.

For the upper bound it suffices to consider \(|a_T|-1\ge Z_h/2\).
For these cutoffs the first grouping gives \eqref{eq:deficit}, and the
one-sided bound gives \(u\ge(3/2-o(1))h\). If \(u>2h\), \eqref{eq:tail} and the exponential
tail bound at the beginning of Section~\ref{sec:critical} give an excess
at most \(e^{-2J+O(h)}=o(Z_h)\). We may thus use \eqref{eq:excess}.
If \(w\le-1\), then \(\Psi_h'\asymp1/h\) gives
\(\cos\theta\gg1/(h\tau_h)\). Since \(\tau_h/h\to0\), this absorbs
the error \(O(p(u)h^{-2})\) in \eqref{eq:excess}, leaving an upper
bound of \(O(e^{-19J})\) for the excess. For \(w\ge0\), convexity of \(I\) gives
\(I(u)\ge I(u_h)+w\). Uniformly up to \(u=2h\) we obtain
\[
 p(u)\ll p(u_h)e^{-w},\qquad
 (-\cos\theta)_+\ll w/(h\tau_h)+e^{-19J}.
\]
Substitution in \eqref{eq:excess} bounds the excess by
\(O(Z_h(1+w)e^{-w})+O(e^{-19J})\), less than \(Z_h/2\) for \(w\)
above a sufficiently large absolute constant and \(h\) sufficiently
large. The bounded interval estimate now applies. Since \(we^{1-w}\)
has maximum \(1\) at \(w=1\), this proves \eqref{eq:gain}.\tinyend

\section{Proof of Theorem~\ref*{thm:location}}\label{sec:location}

We first express a large smooth sum in terms of a single auxiliary
character. The truncation lemma then gives two thresholds for its
maximum. We transfer these bounds to the arithmetic distribution
and invert them to obtain \eqref{eq:inverse} and \eqref{eq:deviation}.

\subsection{A pointwise formula for smooth sums}\label{sec:pointwise}

We call a vector of prime values admissible if \(g(p)\) is a cube root of unity at each prime, with the additional choice \(g(p)=0\) allowed when \(p\equiv1\bmod 3\). We extend \(g\) by complete multiplicativity and use \(\mathcal S_y(g;\alpha)\) and \(M_y(g)\) as in Section~\ref{sec:model}. Our first estimate holds pointwise for every admissible vector as \(y\to\infty\). We impose a restriction on the prime cutoff only when passing from the model to the arithmetic family.

Let \(J_y=\lfloor(\log y)^6\rfloor\). Given a reduced fraction \(a_0/r_0\) with \(r_0\le J_y\) and \(|r_0\alpha-a_0|\le1/J_y\), put \(T=|r_0\alpha-a_0|^{-1}\), with \(T=\infty\) when \(\alpha=a_0/r_0\). We use the decomposition in the proof of \cite[Proposition~7]{DW} (see also \cite[Lemma~4.2]{D}). At most one primitive character \(\xi\) of conductor \(m\le J_y\) satisfies
\[
 \max_{|t|\le1}\R\sum_{p\le y}g(p)\ov{\xi(p)}p^{-1-it}
               \ge\tfrac34\log_2 y .
\]
If such a character exists, is odd and has \(m\mid r_0\), put \(f=g\ov\xi\) and \(\rho=A_2(f(2))\). Then
\begin{equation}\label{eq:pointwise}
 \mathcal S_y(g;\alpha)=\ov{\xi(a_0)}\,A(g,\xi,r_0)\,
            \frac{\sqrt m}{\pi\varphi(m)}H_{g\ov\xi}(T;y)
             +O((\log y)^{4/5}).
\end{equation}
In all other cases only the error term remains. With \(\tau(\xi)=\sum_{a\bmod m}\xi(a)e(a/m)\), the coefficient is
\[
 A(g,\xi,r_0)=\frac{\tau(\xi)}{i\sqrt m}\!
 \prod_{p^j\parallel r_0/m}
 \begin{cases}
  g(p)^j/p^j,&p\mid m,\\
  g(p)^{j-1}(g(p)-\xi(p))/(p^{j-1}(p-1)),&p\nmid m.
 \end{cases}
\]
We take all zeroth powers to be one. Thus \(|A|\le\rho\), with \(|A|=1\) for \(r_0=m\) and \(|A|=|1-f(2)|\) for \(2\nmid m\) and \(r_0=2m\). The choice of \(\xi\) depends only on the values \(g(p)\) for \(p\le y\) and is independent of both \(\alpha\) and its rational approximation.

\sub{Uniqueness of the auxiliary character}
Suppose that two distinct primitive characters \(\xi_j\bmod m_j\) meet the threshold, and choose corresponding \(t_j\). Write
\[
 v_j=(\xi_j(p)p^{it_j}/\sqrt p)_{p\le y},\qquad
 v=(g(p)/\sqrt p)_{p\le y}.
\]
The character \(\nu=\xi_1\ov{\xi_2}\) is nonprincipal modulo \(l=[m_1,m_2]\le J_y^2\). With \(\sigma=1+1/\log y\), the Euler product and partial summation give the one-sided bound
\[
 \R\langle v_1,v_2\rangle=\log|L(\sigma+i(t_2-t_1),\nu)|+O(1)
 \le C\log_3 y.
\]
Replacing \(p^{-1}\) by \(p^{-\sigma}\) for \(p\le y\) and adding the primes \(p>y\) costs \(O(1)\) in total. Truncating the Dirichlet series at \(l\) gives \(|L|\ll\log(3l)\), since \(\nu\) sums to zero over a period and \(|t_2-t_1|\le2\). Hence
\[
 \tfrac32\log_2 y\le\R\langle v,v_1+v_2\rangle
 \le\|v\|\,\|v_1+v_2\|\le(\sqrt2+o(1))\log_2 y,
\]
a contradiction. We now prove \eqref{eq:pointwise}, keeping track of the complex factor that depends on \(a_0\).

\sub{A common cutoff for both phases}
Extend \(g\) to an even function on the integers by setting \(g(-n)=g(n)\) and \(g(0)=0\). The extension is completely multiplicative and bounded in modulus by one. Apply Goldmakher's approximation lemma \cite[Lemma~4.1]{G} to the phases \(\pm\alpha\) with approximants \(\pm a_0/r_0\) and \(M=J_y\ge2(\log y)^4\log_2 y\). For an initial cutoff \(x\ge y\), both new cutoffs are \(\min(x,T)\) and the errors are \(O(\log_2 y)\). Fix \(y\) and let \(x\to\infty\). Absolute convergence of the smooth series allows us to replace the two phases in the sine expansion by \(\pm a_0/r_0\) and truncate both sums at \(T\).

Write \(r=r_0\), group the terms according to \(d=(n,r)\), and put \(s=r/d\). Since \(r\le J_y<y\), every \(d\mid r\) is \(y\)-smooth. Define
\[
 b_s(\psi)=\frac1{\varphi(s)}\sum_{a\bmod s}
     \psi(a)\{e(aa_0/s)-e(-aa_0/s)\}.
\]
By character orthogonality (see \cite[(23)]{DW}),
\[
 2\pi i\mathcal S_y(g;\alpha)
 =\sum_{d\mid r}\frac{g(d)}d
   \sum_{\psi\bmod s} b_s(\psi) H_{g\ov\psi}(T/d;y)+O(\log_2 y).
\]
Only odd characters contribute, and \(\sum_\psi|b_s(\psi)|^2\le4\).

\sub{Contribution of the remaining characters}
A prime on a sum over characters restricts it to odd characters and omits the lift of the selected \(\xi\), if present. Orthogonality gives \(|\sum_\psi' b_s(\psi)\ov{\psi(n)}|\le4\). After combining the coefficients we replace \(T/d\) by
\(U=\min(T/d,\exp((\log y)^2))\ge1\). Rankin's trick bounds the discarded tail by \(O((\log y)/y)\). Let \(K\) be a Schwartz function of integral one whose Fourier transform, with kernel \(e^{-itv}\), is supported on \([-1,1]\). Smooth the cutoff in \(\log n\) with \(W=\ind_{[-1,\log U]}*K\). Each unit interval in \(\log n\) has bounded harmonic mass, and the smoothing error decays at least quadratically with distance from the endpoints. The total cost is \(O(1)\). The Fourier transform of the interval gives \(\|\widehat W\|_1\ll\log(2+\log U)\ll\log_2 y\).

For \(|t|\le1\) put
\[
 G_\psi=\prod_{p\le y}(1-g(p)\ov{\psi(p)}p^{-1-it})^{-1}
\]
and let \(B_\psi\) denote the same product truncated at \(Z=(\log y)^{16}\).
The primitive characters inducing the terms of the primed sum fall below the selection threshold. Omitting the primes dividing \(s\) costs a factor of at most \(\prod_{p\mid s}(1-1/p)^{-1}\ll\log(3s)\). Hence
\[
 |G_\psi|\ll(\log y)^{3/4}\log_2 y,\qquad |B_\psi|\ll\log_2 y.
\]
Define the logarithms by their Euler series. Orthogonality and the Brun--Titchmarsh inequality yield
\[
 \sum_{\psi\bmod s}|\log G_\psi-\log B_\psi|^2
 \ll\varphi(s)\sum_{a\bmod s}^{*}
 \left(\sum_{\substack{Z<p\le y\\p\equiv a\bmod s}}p^{-1}\right)^2
 +s/Z^2\ll(\log_2 y)^2.
\]
The star restricts the sum to reduced residue classes. For the last bound, use \(Z\ge s^2\) and partial summation to bound each inner sum by \(O(\log_2 y/\varphi(s))\).

Expand the shorter products and use the bound on the combined coefficients. This gives \(\sum_\psi' b_s(\psi)B_\psi\ll\log Z\). Integrating the exponential along the segment joining the two logarithms gives
\[
 |G_\psi-B_\psi|\le|\log G_\psi-\log B_\psi|\max(|G_\psi|,|B_\psi|).
\]
By Cauchy--Schwarz and \(\sum_\psi |b_s(\psi)|^2\le4\),
\[
 \left|\sum_\psi' b_s(\psi)G_\psi\right|\ll(\log y)^{3/4}(\log_2 y)^2 .
\]
Fourier inversion costs a factor \(O(\log_2 y)\), as does summation over \(d\mid r\) since \(\sum_{d\mid r}1/d\ll\log_2 y\). Thus the total contribution of the primed sums is
\[
 \ll(\log y)^{3/4}(\log_2 y)^4\ll(\log y)^{4/5}.
\]

\sub{The selected lifts}
If there is no selected character, if it is even, or if \(m\nmid r\), the preceding estimate proves the error bound in \eqref{eq:pointwise}. Otherwise write \(\ell=r/m\). The selected lifts correspond to \(dv=\ell\) and \(s=mv\). For such a lift \(\psi\), the formula for induced Gauss sums and the identity \(\xi(-1)=-1\) give
\[
 b_s(\psi)=\frac{2\ov{\xi(a_0)}\tau(\xi)\mu(v)\xi(v)}{\varphi(mv)}.
\]
Here \(\mu\) denotes the M\"obius function. By inclusion--exclusion over the primes dividing \(v\),
\[
 H_{g\ov\psi}(T/d;y)=\sum_{a\mid v}\frac{\mu(a)f(a)}a H_f(T/(da);y).
\]
Replacing each inner sum by \(H_f(T;y)\) costs \(O(1+\log r)\). Since \(|b_s(\psi)|\le2\), the total error is
\[
 \ll(1+\log r)\sum_{d\mid\ell}\frac1d\sum_{a\mid\ell/d}\frac1a
 \ll(1+\log r)^3 .
\]
After factoring out \(2\ov{\xi(a_0)}\tau(\xi)H_f(T;y)/\varphi(m)\), we are left with
\[
 \sum_{dv=\ell}\frac{g(d)}d\frac{\varphi(m)\mu(v)\xi(v)}{\varphi(mv)}
                 \prod_{p\mid v}(1-f(p)/p).
\]
For \(p^j\parallel\ell\), only \(p\nmid v\) and \(p\parallel v\) contribute. The first term is \(g(p)^j/p^j\). The second vanishes when \(p\mid m\) and otherwise equals
\[
 -\frac{g(p)^{j-1}\xi(p)}{p^{j-1}(p-1)}(1-f(p)/p).
\]
Adding the local terms and dividing the full expansion by \(2\pi i\) gives \eqref{eq:pointwise}, including its complex phase.\tinyend

\sub{The maximum at a fixed prime cutoff}
Suppose \(M_y(g)\ge P_y/2\). Apply Dirichlet's approximation theorem at a point where the maximum is attained. Since \(\beta>4/5\), the main term in \eqref{eq:pointwise} must be present. By \cite[Lemma~5]{DW}, \(|H_{g\ov\xi}(T;y)|\ll E_\xi(y)\). As \(|A|\le2\), we have \(K_\xi(y)\gg P_y\), so \eqref{eq:order-bounds} applies to this character. Now \eqref{eq:gain} and \(|A|\le\rho\) give \(K_\xi(y)\ge(1/2-o(1))P_y\), whence \(\xi\in\mathcal X_y\). All these characters are included in the maximization since \(J_y\le(\log y)^7\).

\subsection{Comparison at two explicit thresholds}\label{sec:thresholds}

Let \(X\to\infty\) with \(X\le\Lambda\rho_\Lambda^2\). By
\eqref{eq:order-bounds}, uniformly for \(\xi\in\mathcal X_X\),
\[
 \frac{\log h_\xi}{h_\xi}
 \ll \log_3 X\sqrt{\frac{\log_4 X}{\log_2 X}} .
\]
Fix \(C_0\) in the definition of \(\epsilon_X\) large enough that the
relative error in \eqref{eq:gain}, both for the supremum and for the
construction at \(w=1\), is at most \(\epsilon_X/8\). This is possible
because \eqref{eq:order-bounds} gives the hypotheses of the truncation
lemma uniformly on \(\mathcal X_X\). Moreover, by
Section~\ref{sec:optimization}, \(Z_{h_\xi}=(\log X)^{-o(1)}\).
Since \(K_\xi(X)\asymp P_X=(\log X)^{\beta+o(1)}\) on this set and
\(\beta>4/5\), we have
\[
 (\log X)^{4/5}=o\big(\epsilon_X K_\xi(X)Z_{h_\xi}\big).
\]

\sub{Upper bound and construction for the lower bound}
Take \(y=X\) in \eqref{eq:pointwise}. If \(M_X(g)\ge P_X/2\), then
\(\xi\in\mathcal X_X\) by Section~\ref{sec:pointwise}. Using
\(|A|\le\rho\) and
\(|a_T|\le1+(1+\epsilon_X/8)Z_{h_\xi}\), we absorb the error in
\eqref{eq:pointwise} to obtain
\begin{equation}\label{eq:smooth-upper}
 M_X(g)\le P_X[1+\epsilon_X/4].
\end{equation}
Indeed, this is automatic when \(M_X(g)<P_X/2\).

For the lower bound, take \(\xi\) attaining \(P_X[1-\epsilon_X/4]\)
and use the nonzero prime values \(g(p)\) from the construction at
\(w=1\) in Section~\ref{sec:optimization}. Since the higher prime powers
and the additional factor at \(2\) contribute \(O(1)\) to the logarithm,
we have
\[
 \R\sum_{p\le X}\frac{g(p)\ov{\xi(p)}}p
 =\log E_\xi(X)+O(1)\ge(\beta+o(1))\log_2 X .
\]
Thus \(t=0\) meets the selection criterion for this \(\xi\).
By \eqref{eq:order-bounds}, \(2m\le J_X\). Choose \(r_0\in\{m,2m\}\)
so that \(|A|=\rho\), and take \(a_0=1\) and
\(\alpha=(1+1/T)/r_0\). The constructed cutoff satisfies
\(\log T/\log X=u_h+1/\tau_h+L^{-8}\sim3h/2\), where \(h=h_\xi\).
In particular \(T\ge J_X\) and \(|r_0\alpha-a_0|=1/T\le1/J_X\),
so \eqref{eq:pointwise} applies with exactly this cutoff.
Since \(|a_T|\ge1+(1-\epsilon_X/8)Z_{h_\xi}\), the error in
\eqref{eq:pointwise} is absorbed by the remaining margin, giving
\begin{equation}\label{eq:smooth-lower}
 M_X(g)\ge P_X[1-\epsilon_X/4].
\end{equation}
It suffices to prescribe the values of \(g\) at the primes up to \(X\).
At \(p\equiv1\bmod3\) the prescribed value has probability
\(p/(3(p+2))\ge7/27\) in the model, and at every other prime it has
probability \(1/3\). Since \(X\le\Lambda\rho_\Lambda^2\le Y_*\) eventually,
independence and \eqref{eq:joint-law} give
\[
 \PP_Q\{\chi(p)=g(p)\text{ for all }p\le X\}
 \ge 5^{-\pi(X)}-O(Q^{-1/5})\ge\tfrac12\,5^{-\pi(X)}.
\]
Here \(\pi(X)=o(\Lambda)\). Every such \(\chi\) satisfies
\(M_X(\chi)=M_X(g)\).

\sub{The approximation error and the gap between thresholds}
With \(\rho_X\) as in Section~\ref{sec:products},
Section~\ref{sec:uniformcut} gives constants \(c,C>0\) such that for
every deterministic \(X=X(Q)\to\infty\) with \(X\le\Lambda\rho_\Lambda^2\),
\begin{equation}\label{eq:cutoff}
 \PP_Q\big\{|M(\chi)-M_X(\chi)|>C\rho_XP_X\big\}
 \ll \exp\!\big(-c\rho_X\min\{X\log X,\Lambda\}\big).
\end{equation}
We will also show that this bound is \(o(e^{-AX})\) for every fixed
\(A>0\), and that \(\rho_X=o(\epsilon_X Z_{h_\xi})\) uniformly for
\(\xi\in\mathcal X_X\).

For either \(b=1-\epsilon_X/2\) or \(b=1+\epsilon_X/4\), take \(\xi\)
attaining \(P_X[b]\). Evaluating the next maximum at this same
character gives
\[
 P_X[b+\epsilon_X/4]-P_X[b]
 \ge\frac{\epsilon_X}{4}K_\xi(X)Z_{h_\xi}
 \ge\frac{\epsilon_X}{12}P_X Z_{h_\xi}>C\rho_XP_X
\]
for large \(X\). Outside the exceptional set in \eqref{eq:cutoff},
\eqref{eq:smooth-upper} therefore gives \(M(\chi)<P_X[1+\epsilon_X/2]\).
For characters with the prescribed prime values,
\eqref{eq:smooth-lower} gives \(M(\chi)>P_X[1-\epsilon_X/2]\) outside the
same set. Subtracting its probability leaves at least
\(\tfrac12\,5^{-\pi(X)}-o(e^{-X})\ge\tfrac14\,5^{-\pi(X)}\). Thus
\begin{equation}\label{eq:two-tails}
 \begin{aligned}
  1-F_Q(P_X[1+\epsilon_X/2])&\ll\exp\!\big(-c\rho_X\min\{X\log X,\Lambda\}\big),\\
  1-F_Q(P_X[1-\epsilon_X/2])&\ge\exp(-O(X/\log X)).
 \end{aligned}
\end{equation}
The first bound is \(o(e^{-X})\), and the second exceeds \(e^{-X}\).
This proves the first line of \eqref{eq:quantile} even with
\(\epsilon_X/2\) in place of \(\epsilon_X\).
By monotonicity and right continuity of \(F_Q\),
\[
 P_X[1-\epsilon_X/2]<F_Q^{-1}(1-e^{-X})\le P_X[1+\epsilon_X/2].
\]
Indeed, the distribution function stays below \(1-e^{-X}\) in a
right neighborhood of the lower endpoint. Strict increase of
\(c\mapsto P_X[c]\) now gives both strict inequalities in the second
line of \eqref{eq:quantile}, including at jumps.

\subsection{A uniform approximation at the prime cutoff}\label{sec:uniformcut}

\sub{Choice of the larger cutoff}
Take \(X'=X^{1+\rho_X}\). We have
\(-\log\rho_X=o(\log_2 X)\), and \(\rho_X\) decreases for large \(X\).
Since \(X\le\Lambda\rho_\Lambda^2\), it follows that
\[
 \frac{\rho_X\log X}{\log_2 X}\longrightarrow\infty,\qquad
 \frac{\rho_X\Lambda}{X}\ge\frac1{\rho_\Lambda}\longrightarrow\infty.
\]
Hence \(\rho_X\min\{X\log X,\Lambda\}\) is \(o(\Lambda)\)
and grows faster than \(X\). Also
\(P_X=(\log X)^{\beta+o(1)}\) gives \(\rho_XP_X\to\infty\).
By \eqref{eq:order-bounds} and Section~\ref{sec:optimization},
uniformly for \(\xi\in\mathcal X_X\),
\[
 -\log Z_{h_\xi}\ll h_\xi\log h_\xi
 \ll\sqrt{\log_2 X}\,
       \frac{(\log_3 X)^{1+2\delta}}{(\log_4 X)^{2\delta}}
 =o(-\log\rho_X).
\]
Here the denominator tends to infinity since \(\delta>0\).
Also \(\log(1/\epsilon_X)=O(\log_3 X)=o(-\log\rho_X)\).
Thus \(\rho_X=o(\epsilon_X Z_{h_\xi})\).

Apply \eqref{eq:pointwise} at a maximizing point for \(M_X(\chi)\). If the main term is
present, then \(|A|\le2\) and \(|H_{\chi\ov\xi}(T;X)|\ll E_\xi(X)\) by
\cite[Lemma~5]{DW}. Since \(m\le J_X\le(\log X)^7\), this term is
\(O(K_\xi(X))=O(P_X)\). The error is \(O((\log X)^{4/5})=o(P_X)\).
Thus \(M_X(\chi)\ll P_X\) for every \(\chi\).

Separate the prime factors in \((X,X']\) from the \(X\)-smooth part of
each integer. By absolute convergence,
\[
 \mathcal S_{X'}(\chi;\alpha)-\mathcal S_X(\chi;\alpha)
 =\sum_{\substack{d>1\\ p\mid d\,\Rightarrow\, X<p\le X'}}
       \frac{\chi(d)}d\,\mathcal S_X(\chi;d\alpha).
\]
Taking supremum norms gives
\[
 |M_{X'}(\chi)-M_X(\chi)|
 \le M_X(\chi)\left(\prod_{X<p\le X'}(1-1/p)^{-1}-1\right)
 \ll \rho_X P_X .
\]
Indeed, Mertens' formula gives the product as \((1+\rho_X)(1+O(1/\log X))\),
and \(1/\log X=o(\rho_X)\).

\sub{Moments on dyadic prime intervals}
Following the decomposition in \cite[Proposition~10]{DW}, take \(a_1=10^{-7}\). For \(U=2^jX'\le Q^{a_1}\), \(j\in\mathbb Z_{\ge0}\), set
\[
 k=\min\left\{\lceil X\rceil,\left\lfloor\frac{\Lambda}{10^4\log U}\right\rfloor\right\}.
\]
For each interval \(I\subset(U,2U]\) and each real \(\theta\), the moment argument of Section~\ref{sec:primemoments} gives
\[
 \E_Q\left|\sum_{p\in I}\frac{\chi(p)e(p\theta)}p\right|^{2k}
 \ll (Ck/U)^k+Q^{-1/4}.
\]
For the model, apply Hoeffding's inequality to the real and imaginary parts
and use \(\sum_{p>U}p^{-2}\ll1/U\). In the arithmetic moment, every monomial has
radical at most \((2U)^{2k}\le Q^{3/10^4}\), and the total coefficient mass is
at most \((\sum_{U<p\le2U}1/p)^{2k}\le1\). Thus \eqref{eq:moment-transfer} applies term by
term even when \(X'>Y_*\). Apply Markov's inequality at the threshold
\((\log U)^{-4}\) on a phase grid of spacing at most \(U^{-2}\) with
\(O(U^2)\) points. The grid error is \(O(U^{-1})\). Taking the union over
the grid and the \(O(U^2)\) possible prime intervals gives
\[
 \sup_{I,\theta}\left|\sum_{p\in I}\frac{\chi(p)e(p\theta)}p\right|
 \ll(\log U)^{-4}
\]
with exceptional probability
\[
 \ll U^4\left\{\left(\frac{Ck(\log U)^8}{U}\right)^k
                    +Q^{-1/4}(\log U)^{8k}\right\}.
\]

\sub{Summing the exceptional probabilities}
Since \(k\le2X\) and \(U\ge X^{1+\rho_X}\), we have
\[
 \frac{Ck(\log U)^8}{U}
 \le 2C(\log U)^8 U^{-\rho_X/(1+\rho_X)}
 \le U^{-\rho_X/3}.
\]
The last step is uniform because \((\log_2 U)/\log U\) decreases for
large \(U\) and \((\log_2 X)/\log X=o(\rho_X)\). As
\(\Lambda/(10^4\log U)\ge1000\), we have
\(k\log U\gg\min\{X\log X,\Lambda\}\). Thus for some \(c>0\),
\[
 \left(\frac{Ck(\log U)^8}{U}\right)^k
 \le\exp\!\big(-2c\rho_X\min\{X\log X,\Lambda\}\big).
\]
The same power is at most \(U^{-12}\). For \(U<X^2\) this follows from
the last display, since the magnitude of the exponent grows faster than
\(X\). For \(U\ge X^2\) the base is at most \(U^{-1/3}\) and \(k\ge999\)
eventually. Taking the geometric mean of the two bounds gives
\[
 \sum_U U^4\left(\frac{Ck(\log U)^8}{U}\right)^k
 \le \exp\!\big(-c\rho_X\min\{X\log X,\Lambda\}\big)\sum_U U^{-2}.
\]
The dyadic sum is bounded for every \(X\). Since
\(k\log_2 U\le\Lambda(\log_2 U)/\log U=o(\Lambda)\) uniformly, the
second term contributes \(Q^{-1/4+4a_1+o(1)}\) over all \(O(\Lambda)\) blocks.

\sub{Completion of the approximation}
For \(n\le Q^{a_1}\) with \(P^+(n)>X'\), group the terms by the largest prime factor as in Section~\ref{sec:arithmetic}. In each block the remaining factor has harmonic sum \(O(\log U)\). Thus the total error is
\[
 \ll\sum_{j\ge0}\big(\log(2^jX')\big)^{-3}\ll(\log X')^{-2}.
\]
For \(Q^{a_1}<n\le Q^{21/40}\), the large sieve argument of
Section~\ref{sec:arithmetic} with the fixed integer \(k_0=\lceil3/a_1\rceil\)
gives an error \(O(\Lambda^{-2})\) outside a set of probability \(Q^{-19/40+o(1)}\).
Completing the smooth sum costs \(O((\log X')e^{-a_1\Lambda/\log X'})=o(1)\)
by Rankin's trick, since \(\log X'\le2\log\Lambda\). Discarding \(q<\sqrt Q\)
costs \(O(Q^{-1/2})\) in probability. The remaining Fourier truncation error
is \(O(Q^{-1/40}\log Q)\) by \cite[(2.1)--(2.2)]{LN}.

All the exceptional probabilities that decay as a fixed power of \(Q\)
are smaller than the bound in \eqref{eq:cutoff}, since
\(\rho_X\min\{X\log X,\Lambda\}=o(\Lambda)\). Outside the combined
exceptional set, \(|M(\chi)-M_{X'}(\chi)|=o(1)\). Since
\(\rho_XP_X\to\infty\), adding the error from enlarging the cutoff
proves \eqref{eq:cutoff}, and hence \eqref{eq:two-tails} and \eqref{eq:quantile}.\tinyend

\subsection{The upper tail at a prescribed threshold}\label{sec:inversiontail}

\sub{The range of the tail probability}
Suppose \(V\to\infty\) and \(V\le P_\Lambda[1-\epsilon_\Lambda]\).
For any fixed \(0<\kappa<1\), set
\[
 X=\Lambda\exp(-(\log\Lambda)^\kappa).
\]
Since \((\log\Lambda)^\kappa\) grows faster than
\(\sqrt{\log_2\Lambda}(\log_3\Lambda)^{1+2\delta}\), we have
\(X\le\Lambda\rho_\Lambda^2\) eventually. Also
\(\log X\sim\log\Lambda\), so \(\epsilon_X/\epsilon_\Lambda\to1\).

Let \(\xi\) attain \(P_\Lambda[1-\epsilon_\Lambda]\).
By \eqref{eq:order-bounds}, \(m\le(\log X)^7\). For \(p\nmid m\),
some cube root has projection at least \(1/2\) on \(\xi(p)\),
so the squared denominator in that local factor is at most
\(1-1/p+1/p^2<1\). Thus \(K_\xi\) is nondecreasing in the cutoff.
The conductor range also grows, giving \(P_X\le P_\Lambda\).
By Mertens' estimate,
\[
 1\le \frac{K_\xi(\Lambda)}{K_\xi(X)}
 \le\prod_{X<p\le\Lambda}(1-1/p)^{-1}
 =1+O((\log\Lambda)^{\kappa-1})
 =1+o(\epsilon_\Lambda Z_{h_\xi}).
\]
The last step uses \(\epsilon_\Lambda Z_{h_\xi}=(\log\Lambda)^{-o(1)}\).
As \(Z_{h_\xi}=o(1)\) and \(P_\Lambda[1-\epsilon_\Lambda]\ge P_\Lambda\)
eventually, \(K_\xi(\Lambda)\ge(1-o(1))P_\Lambda\). It follows that
\(K_\xi(X)\ge(1-o(1))P_X\), so \(\xi\in\mathcal X_X\).
Comparing this same character at the two cutoffs gives
\[
 \begin{aligned}
 \frac{P_X[1-\epsilon_X/2]-P_\Lambda[1-\epsilon_\Lambda]}{K_\xi(X)}
 &\ge (\epsilon_\Lambda-\epsilon_X/2)Z_{h_\xi}
              +o(\epsilon_\Lambda Z_{h_\xi})\\
 &= (1/2+o(1))\epsilon_\Lambda Z_{h_\xi}>0.
 \end{aligned}
\]
Hence \(V<P_X[1-\epsilon_X/2]\). The lower bound in
\eqref{eq:two-tails} yields \(1-F_Q(V)>0\) and
\begin{equation}\label{eq:range}
 R=-\log(1-F_Q(V))\ll_\kappa\frac{X}{\log X}
 \asymp\frac{\Lambda\exp(-(\log\Lambda)^\kappa)}{\log\Lambda}.
\end{equation}
For the opposite bound, take \(\gamma=1/8\) and use
\(\eta,E_Q\) from Theorem~\ref{thm:limit}. By \eqref{eq:shift},
\[
 1-F_Q(V)\le 1-F_\infty(V-2\eta)+E_Q\longrightarrow0,
\]
since \(V-2\eta\to\infty\). Thus \(0<F_Q(V)<1\) eventually and
\(R\to\infty\). For each \(Q,V\), the number \(R\) is deterministic,
and \eqref{eq:range} gives \(R\le\Lambda\rho_\Lambda^2\). Applying
the first line of \eqref{eq:quantile} at \(X=R\) gives
\[
 F_Q(P_R[1-\epsilon_R])<1-e^{-R}=F_Q(V)<F_Q(P_R[1+\epsilon_R]).
\]
Monotonicity gives \eqref{eq:inverse} without any assumption on the
size of a jump at \(V\).

\sub{The size of the deviation in both ranges}
For a prescribed quantile use \(R=X\) and
\(V=F_Q^{-1}(1-e^{-X})\). By the second line of \eqref{eq:quantile},
this pair satisfies the same strict bounds as in \eqref{eq:inverse}.
In this case we do not need \(F_Q(V)=1-e^{-X}\). For either pair
the map \(c\mapsto P_R[c]\) takes the value \(V\) at a unique point
of \((1-\epsilon_R,1+\epsilon_R)\), by strict increase and continuity.

Let \(\xi_R\) attain \(P_R\). Evaluate the lower endpoint at
\(\xi_R\) and use \(K_\xi(R)\le P_R\) at the upper endpoint to get
\[
 (1-\epsilon_R)Z_{h_{\xi_R}}
 < \frac{V}{P_R}-1
 < (1+\epsilon_R)\max_{\xi\in\mathcal X_R} Z_{h_\xi}.
\]
In particular \(V\sim P_R\). With \(D=\log R\), the product estimates
of Section~\ref{sec:largeproducts} give
\(V=D^\beta(\log D)^{-1/4+o(1)}\). Hence
\(\log D\sim\beta^{-1}\log V\), which yields the first part of
\eqref{eq:deviation}. By \eqref{eq:order-bounds}, uniformly on
\(\mathcal X_R\), we have \(\log h_\xi\sim\tfrac12\log_2 D\).
Using \(-\log Z_h\sim(3/2)h\log h\) from
Section~\ref{sec:optimization} in the preceding strict bounds gives
\[
 \frac{\sqrt{\log V}\,\log_2 V}{\sqrt{\log_3 V}}
 \ll -\log\left(\frac{V}{P_R}-1\right)
 \ll \sqrt{\log V}\,\frac{(\log_2 V)^{1+2\delta}}{(\log_3 V)^{2\delta}}.
\]
Both bounds are \((\log V)^{1/2+o(1)}\). This proves
\eqref{eq:deviation} in both ranges and completes the proof of
Theorem~\ref{thm:location}.\tinyend

\section{Proof of Theorem~\ref*{thm:relative}}\label{sec:relative}

The values at the small primes determine the auxiliary character.
After fixing these values, we vary the random variables on a disjoint
interval of large primes. Conditioning on the active primes leaves
independent, equiprobable signs. Counting configurations by the number
of positive signs will allow us to compare the short interval around
\(V\) with the strict upper tail.

\subsection{Reduction to a common finite model}\label{sec:finite}

Fix \(0<\gamma<1/4\), take \(\eta\) and \(E_Q\) as in
Theorem~\ref{thm:limit}, and put \(Y_*=10^{-3}\Lambda\).
Write \(W=\mathcal S_{Y_*}(Y;\cdot)\). By \eqref{eq:joint-law} and \eqref{eq:finite-model},
both \(1-F_Q(V)\) and \(1-F_\infty(V)\) lie between
\(\PP(\|W\|_\infty>V+\eta)-E_Q\) and
\(\PP(\|W\|_\infty>V-\eta)+E_Q\), after increasing \(C_\gamma\) if needed.
Thus, for the strict upper tail \(\mathcal U=\{\|W\|_\infty>V+2\eta\}\),
\begin{equation}\label{eq:short-interval}
 \begin{aligned}
 |F_Q(V)-F_\infty(V)|
   &\le\PP\big\{\big|\|W\|_\infty-V\big|\le2\eta\big\}+2E_Q,\\
 \PP(\mathcal U)&\le 1-F_Q(V)+E_Q .
  \end{aligned}
\end{equation}

\sub{A uniform truncation estimate}
Fix \(0<c<\gamma/3\). For \(X\to\infty\) with \(X\le\Lambda^c\), put \(y=X(\log X)^6\).
For each dyadic block starting at \(U=2^j y<Y_*\), \(j\ge0\),
repeat the proof of \eqref{eq:prime-sums} for the random model
with \(k=\lceil20X\rceil\) and threshold \((\log U)^{-9/4}\).
The sum of the exceptional probabilities is
\[
 \ll\sum_U U^4(Ck(\log U)^{9/2}/U)^k\ll e^{-10X}.
\]
The expression in parentheses is \(O((\log X)^{-3/2})\) in the first
block and decreases by a factor of at least \(4/3\) each time \(U\)
doubles. Outside this exceptional set, grouping by the largest prime factor yields
\begin{equation}\label{eq:random-cutoff}
 \|W-\mathcal S_y(Y;\cdot)\|_\infty
 \ll\sum_U(\log U)^{-5/4}\ll(\log X)^{-1/4}.
\end{equation}
We may end the last block at \(Y_*\).
Moreover, Mertens' estimates give, for every vector,
\[
 |M_y(Y)-M_X(Y)|\ll
 (\log y)\sum_{X<p\le y}\frac1p\ll\log_2 X .
\]
We use \eqref{eq:random-cutoff} first to locate \(V\) and then to identify the
auxiliary character near \(V\). All changes in the maximum will be
measured using \(W\) itself.

\subsection{Locating the threshold and selecting a character}\label{sec:locate}

\sub{A lower bound for the exceedance probability}
Choose \(\xi\) attaining \(P_X\). At each \(p\le X\) with \(p\nmid m\) take a cube root \(g(p)\) maximizing the local factor, and set \(g(p)=1\) at primes dividing \(m\). In the logarithm of the
product, the terms of degree at least two and the extra factor at \(2\)
contribute \(O(1)\) in total. Since \(P_X=(\log X)^{\beta+o(1)}\)
and \(\sqrt m/\varphi(m)\ll1\), we have
\[
 \R\sum_{p\le X}g(p)\ov{\xi(p)}/p
 =\log E_\xi(X)+O(1)\ge(\beta+o(1))\log_2 X.
\]
Thus \(t=0\) already meets the selection criterion for \(\xi\) in
Section~\ref{sec:pointwise}. By \eqref{eq:order-bounds}, \(2m\le J_X\). Choose \(r_0\in\{m,2m\}\) so that the
coefficient in \eqref{eq:pointwise} satisfies \(|A|=\rho\), and take \(\alpha=1/r_0\).
Then \(T=\infty\), so \eqref{eq:pointwise} gives
\[
 M_X(g)\ge P_X-O((\log X)^{4/5}).
\]
The probability of matching \(g(p)\) for all \(p\le X\) in the random model is at least
\(5^{-\pi(X)}\). Apply \eqref{eq:random-cutoff} and the deterministic bound following it,
discard an exceptional set of probability \(O(e^{-10X})\), and use the
comparison with the finite model. Since \(E_Q=o(e^{-X})\) and
\(\log_2 X=o((\log X)^{4/5})\), for a sufficiently large constant \(C\)
we obtain
\[
 1-F_Q\big(P_X-C(\log X)^{4/5}\big)\ge\exp(-CX/\log X).
\]
We choose \(C\) large enough to leave a margin greater than \(\eta\)
for the strict upper tail.

First take \(X=\Lambda^c\). By \eqref{eq:order-bounds}, a
character attaining \(P_\Lambda\) has conductor \(m\le(\log X)^7\).
Since \(\sum_{X<p\le\Lambda}1/p=O_c(1)\), it follows that
\(P_X\gg_c P_\Lambda\). The threshold in the preceding display eventually
exceeds \(V\). Hence \(F_Q(V)<1\) and \(R\ll_c\Lambda^c/\log\Lambda\).
By \eqref{eq:shift},
\(1-F_Q(V)\le1-F_\infty(V-2\eta)+E_Q\to0\), so \(R\to\infty\).
As \(c\) can be arbitrarily small, \(R=\Lambda^{o(1)}\).

Now take \(X=R\) and put \(D=\log R\). The probability lower bound is
then strictly greater than \(e^{-R}=1-F_Q(V)\), so monotonicity gives
\[
 V\ge P_R-O(D^{4/5}).
\]

\sub{The cutoff length from the first grouping}
With \(X=R\) we have \(y=RD^6\). Let \(\mathcal C\) consist of the vectors
for which \(\big|\|W\|_\infty-V\big|\le2\eta\) and \eqref{eq:random-cutoff} holds
with a fixed sufficiently large constant. By the exceptional probability
bound preceding \eqref{eq:random-cutoff}, the part of the short interval
in \eqref{eq:short-interval} outside \(\mathcal C\) has probability
\(O(e^{-10R})\). In particular,
\begin{equation*}
 |F_Q(V)-F_\infty(V)|\le\PP(\mathcal C)+O(e^{-10R}+E_Q).
\end{equation*}
For a vector in \(\mathcal C\), choose \(\alpha\) with
\(|W(\alpha)|=\|W\|_\infty\). By \eqref{eq:random-cutoff} and the lower bound for \(V\),
\[
 |\mathcal S_y(Y;\alpha)|\ge P_R-O(D^{4/5}).
\]
Choose a rational approximation \(a_0/r_0\) to \(\alpha\) as in \eqref{eq:pointwise}.
Since \(P_R=D^{\beta+o(1)}\) and \(\beta>4/5\), the main term in \eqref{eq:pointwise}
must be present. Lemma~5 of \DW{} gives \(K_\xi(y)\gg P_R\).
Also \(m\le J_y\le D^7\), so by Mertens' estimates
\[
 K_\xi(y)=K_\xi(R)(1+O(\log D/D))\le P_R(1+O(\log D/D)).
\]
In particular, \(K_\xi(R)\gg P_R\), and \eqref{eq:order-bounds} gives \(h=h_\xi\to\infty\)
and \(h\log h=o(\log D)\).

Combining \eqref{eq:pointwise} and \(|A|\le\rho\) with the upper bound from the first
grouping in Section~\ref{sec:firstgroup}, we obtain
\[
 1-O(D^{4/5}/P_R+\log D/D)\le |a_T|\le 1+O(\log h/h^2).
\]
The corollary in Section~\ref{sec:firstgroup} gives \(\log T/\log y\to\infty\).
Substituting the upper bound into \eqref{eq:pointwise} also gives
\(K_\xi(R)\ge(1-o(1))P_R\), whence \(\xi\in\mathcal X_R\).
For every assignment of the values at \(p\le y\), the criterion preceding
\eqref{eq:pointwise} selects at most one odd primitive character \(\xi\).
The test \(m\mid r_0\) is separate. On \(\mathcal C\) the selected
character exists and is the same at every maximizing point and for
every allowed rational approximation.

\subsection{Changing the values at large primes}\label{sec:largeprimes}

\sub{A common condition on the prime interval}
Let \(P\) be deterministic, with \(y<P\le\eta^{-1}\). We require
\[
 \frac{\log(T/(2P))}{\log y}\longrightarrow\infty
 \qquad\text{uniformly on }\mathcal C,
\]
with the usual convention at \(T=\infty\). We verify this condition for two choices of \(P\) in Section~\ref{sec:interval}. In this range \(2P<Y_*\) eventually. Also \(P/\log P\gg RD^5\), since \(y=RD^6\).

For \(P<p\le2P\), we have \(p>r_0\), so \(pa_0/r_0\) is reduced and
\[
 |r_0p\alpha-pa_0|=p/T\le 1/J_y,\qquad
 \frac{\log(T/p)}{\log y}\longrightarrow\infty .
\]
For both \(t=T\) and \(t=T/p\), the tail estimate of Section~\ref{sec:groupingerror} gives
\[
 |H_f(t;y)-G_f(y)|\ll E_\xi(y)\log y/\log t=o(E_\xi(y)).
\]
The difference vanishes if \(T=\infty\). As \(|a_T|\ge1-o(1)\) and
\(\rho\le2\), we have \(|H_f(T;y)|\gg E_\xi(y)\). Thus the ratio of the
two truncated sums is \(1+o(1)\). In \eqref{eq:pointwise}, only the numerator of the
approximating fraction and the cutoff change. The selected character and
the local coefficient are the same for both phases. The ratio of the two main terms is therefore \(\ov{\xi(p)}(1+o(1))\). The errors from \eqref{eq:pointwise} and \eqref{eq:random-cutoff} are \(O(D^{4/5}+1)=o(P_R)\), while \(|W(\alpha)|\ge V-2\eta\gg P_R\). It follows uniformly that
\begin{equation}\label{eq:dilation}
 W(p\alpha)=(\ov{\xi(p)}+o(1))W(\alpha),\qquad P<p\le2P.
\end{equation}

\sub{Conditioning before the choice of signs}
First fix the values at all \(p\le Y_*\) outside \((P,2P]\).
Since \(y<P\), this determines the selected character. If none exists,
\(\mathcal C\) is impossible. Otherwise, at each prime in the interval
let \(\zeta_p^+\) and \(\zeta_p^-\) be the cube roots maximizing and
minimizing \(\R(\zeta\ov{\xi(p)})\), breaking ties in a fixed order.
Since \(p>J_y\ge m\), these projections are at least \(1/2\) and at
most \(-1/2\), respectively.

Call \(p\) active if \(Y_p\) equals one of these two roots. Given the
outside values, the primes are active independently, each with
probability at least \(2/5\). By the prime number theorem and Hoeffding's
inequality, the number \(n\) of active primes is at least \(cP/\log P\)
except with conditional probability \(O(e^{-cP/\log P})\), for some
absolute \(c>0\).

Now reveal the active set and all inactive values. Denote all the
information revealed so far by \(\mathcal D\). Given \(\mathcal D\),
the active signs are independent and equiprobable because the two
roots have equal mass. We have imposed no condition on \(\|W\|_\infty\)
or on the truncation error.

\subsection{From a short interval to the strict upper tail}\label{sec:chain}

\sub{Flipping a nonempty set of coordinates}
Start from any vector in \(\mathcal C\). At a maximizing point \(\alpha\),
\eqref{eq:dilation} holds for every prime in the interval. Change a nonempty
set \(E\) of active coordinates from \(\zeta_p^-\) to \(\zeta_p^+\).
Write \(W'\) for the resulting sum and put \(s=\sum_{p\in E}1/p\).
On the space of continuous \(1\)-periodic functions with the supremum
norm, define \((\mathcal U_p F)(\alpha)=F(p\alpha)\).
Absolute convergence allows us to replace the local factors one at a time, giving
\[
 W'=\prod_{p\in E}(1-\zeta_p^-\mathcal U_p/p)
                    (1-\zeta_p^+\mathcal U_p/p)^{-1}W .
\]
Each \(\mathcal U_p\) has norm one. Comparison with \(\prod_{p\in E}(1+1/p)/(1-1/p)=1+2s+O(s^2)\) bounds the total operator norm of the terms of degree at least two by \(O(s^2)\).

Since \(|W(\alpha)|=\|W\|_\infty\) at the original maximizing point,
division by \(W(\alpha)\) leaves a remainder of size \(O(s^2)\).
Applying \eqref{eq:dilation} to the linear terms gives
\[
 \R\frac{W'(\alpha)-W(\alpha)}{W(\alpha)}
 =\sum_{p\in E}\frac{\R((\zeta_p^+-\zeta_p^-)\ov{\xi(p)})}{p}
       +o(s)+O(s^2)\ge s/2 .
\]
Indeed, each projection difference is at least one, the error in
\eqref{eq:dilation} is uniform in \(p\), and \(1/(2P)\le s\ll1/\log P\)
for every nonempty \(E\). Consequently
\[
 \|W'\|_\infty\ge(V-2\eta)(1+1/(4P))>V+2\eta,
\]
where the last inequality follows from \(V>16P\eta+2\eta\), valid eventually because \(P\eta\le1\) and \(V\to\infty\). No estimate on the new vector's truncation error is required.

\sub{Counting sign configurations by level}
Given \(\mathcal D\), start with all signs negative and turn them
positive one at a time in a uniformly random order, independent of the
original signs. Give level \(j\) of this chain weight
\(q_j=2^{-n}\binom nj\). Each prescribed set of \(j\) positive signs
occurs at level \(j\) with probability \(1/\binom nj\). Its expected
weight is therefore \(2^{-n}\), exactly its conditional probability.
In particular, the expected total weight of the levels in
\(\mathcal C\) is \(\PP(\mathcal C\mid\mathcal D)\), and the same holds
for \(\mathcal U\).

If a level belongs to \(\mathcal C\), every later level belongs to
\(\mathcal U\). To see this, flip all the intervening signs at once
from the level in \(\mathcal C\). Since \(\mathcal C\cap\mathcal U=\varnothing\), the chain meets
\(\mathcal C\) at most once.

Suppose \(n\ge cP/\log P\). Then \(n\gg RD^5\), so \(R=o(n)\).
For \(|j-n/2|\le5\sqrt{nR}\) we claim that
\[
 q_j\ll\sqrt{R/n}\sum_{k>j}q_k.
\]
Indeed, for \(1\le\ell\le\sqrt{n/R}\) we have \(j+\ell\le n\) eventually and
\[
 \left|\log\frac{q_{j+\ell}}{q_j}\right|
 \le\sum_{k=j}^{j+\ell-1}\left|\log\frac{n-k}{k+1}\right|
 \ll \ell\sqrt{R/n}+\ell^2/n\ll1.
\]
Hence \(q_{j+\ell}\gg q_j\), and summing over \(\ell\) proves the claim. The total weight outside the
central range is at most \(2e^{-50R}\) by Hoeffding's inequality.

If the chain meets \(\mathcal C\) at a central level \(j\), the sum
over \(k>j\) is at most the total weight in \(\mathcal U\). If it meets
\(\mathcal C\) elsewhere, the noncentral bound suffices. Taking expectations
over the random order gives, whenever \(n\ge cP/\log P\),
\[
 \PP(\mathcal C\mid\mathcal D)
 \ll \sqrt{\frac{R\log P}{P}}\,\PP(\mathcal U\mid\mathcal D)+e^{-20R}.
\]

For the fixed outside values, multiply this inequality by
\(\ind_{\{n\ge cP/\log P\}}\) before averaging over the active set and
the inactive values. This indicator is determined by \(\mathcal D\).
We may drop it on the right. On the left the omitted cases cost
\(O(e^{-cP/\log P})\) by Section~\ref{sec:largeprimes}. If no character was selected, the
conditional probability of \(\mathcal C\) is zero. Averaging over all
outside values therefore counts the strict upper tail only once.
Since \(P/\log P\gg RD^5\), we conclude that
\[
 \PP(\mathcal C)\ll
 \sqrt{\frac{R\log P}{P}}\,\PP(\mathcal U)+e^{-20R}.
\]

\subsection{Two choices of the prime interval}\label{sec:interval}

In Section~\ref{sec:locate} we discarded the part of the short
interval where \eqref{eq:random-cutoff} fails. Restoring its
probability \(O(e^{-10R})\) and using the second inequality in
\eqref{eq:short-interval} for \(\PP(\mathcal U)\) gives
\[
 \begin{aligned}
 |F_Q(V)-F_\infty(V)|
 &\le\PP(\mathcal C)+O(e^{-10R}+E_Q)\\
 &\ll\sqrt{\frac{R\log P}{P}}\,(e^{-R}+E_Q)
          +e^{-20R}+e^{-10R}+E_Q .
 \end{aligned}
\]
Since \(P/\log P\gg RD^5\), the square root is \(O(D^{-5/2})\).
Dividing by \(1-F_Q(V)=e^{-R}\) therefore gives
\begin{equation}\label{eq:final-comparison}
 \frac{|F_Q(V)-F_\infty(V)|}{1-F_Q(V)}
 \ll\sqrt{\frac{R\log P}{P}}+e^{-9R}+e^R E_Q .
\end{equation}
Whenever \(\log P=o(R)\), the last two terms are absorbed by the first. Indeed \(R=\Lambda^{o(1)}\) gives \(e^R E_Q\ll_\gamma e^{-10R}\), whereas the first term is at least \(P^{-1/2}=e^{-o(R)}\).

\sub{The estimate for every fixed exponent}
Fix \(\gamma=1/8\) and \(A>0\), and take \(P=R^{2A+4}\). Then \(y<P\le\eta^{-1}\) eventually and \(\log P=o(R)\). Since \(\log(2P)/\log y=O_A(1)\), the qualitative estimate in Section~\ref{sec:locate} gives the cutoff condition of Section~\ref{sec:largeprimes}. Hence \eqref{eq:final-comparison} gives
\[
 \frac{|F_Q(V)-F_\infty(V)|}{1-F_Q(V)}
 \ll_A \sqrt{\log R}\,R^{-A-3/2}=o(R^{-A}).
\]
The two upper tails are therefore asymptotically equal, so we may divide by \(1-F_\infty(V)\) instead. This proves \eqref{eq:relative}. Taking logarithms gives \(-\log(1-F_\infty(V))=R+o(1)\), which justifies the replacement in \eqref{eq:relative}.

\sub{The explicit bound}
Return to any fixed \(0<\gamma<1/4\) and use \(P=P_1\) from Theorem~\ref{thm:relative}. By \eqref{eq:order-bounds}, \(h_*\to\infty\) and \(h_*\log h_*=o(\log D)\). Since \(D=o(\log\Lambda)\),
\[
 \frac{\log P_1}{D}
 =\min\left\{(3/2-\gamma)h_*,\,
          (1/2-\gamma)\frac{\log\Lambda}{D}\right\}\to\infty .
\]
Thus \(y<P_1\le\eta^{-1}\) and \(\log P_1=O(Dh_*)=o(R)\).

It remains to verify the cutoff condition. Uniformly on \(\mathcal C\), Section~\ref{sec:locate} and \eqref{eq:order-bounds} give
\[
 1-|a_T|\le C\big(D^{4/5}/P_R+\log D/D\big)
 \le e^{-3h_\xi\log h_\xi}
\]
for all sufficiently large \(Q\), since \(P_R=D^{\beta+o(1)}\), \(\beta>4/5\) and \(h_\xi\log h_\xi=o(\log D)\). The one-sided bound proved at the beginning of Section~\ref{sec:critical} now gives \(\log T/\log y\ge(3/2-o(1))h_\xi\). Since \(\xi\in\mathcal X_R\), we have \(h_*\le h_\xi\), and hence
\[
 \frac{\log(T/(2P_1))}{\log y}
 \ge (3/2-o(1))h_\xi-(3/2-\gamma)h_*-o(1)
 \ge(\gamma-o(1))h_\xi\to\infty .
\]
Equation \eqref{eq:final-comparison} with \(P=P_1\) proves \eqref{eq:explicit}.\tinyend

\sub{Dependence on the prime interval}
The proof counts the upper tail once for each fixed choice of the
interval. To compare two choices, observe that
\[
 \log\frac{P_1(\gamma/2)}{P_1(\gamma)}
 \ge \frac{\gamma}{2}\min\{h_*D,\log\Lambda\},\qquad
 \log P_1(\gamma/2)\le\tfrac32\log P_1(\gamma).
\]
Since \(\min\{h_*,(\log\Lambda)/D\}\to\infty\), replacing \(\gamma\)
by \(\gamma/2\) in \eqref{eq:explicit} reduces the square root by a
factor exceeding every fixed power of \(D\).


\begingroup
\small
\Needspace{0.80\textheight}
\phantomsection

\endgroup

\Needspace{17\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{Author information}
\section*{Author information}
{\setlength{\parskip}{0pt}
\authorcontact{author-dong}{Zikang Dong}
  {School of Mathematical Sciences, Soochow University}
  {Suzhou 215006, P. R. China}
  {zikangdong@gmail.com}
\authorcontact{author-feng}{Bin Feng}
  {School of Mathematics and Big Data, Chongqing University of Education}
  {Chongqing 400065, P. R. China}
  {binfengcq@163.com}
\authorcontact{author-wang}{Ruihua Wang}
  {School of Fundamental Sciences, Hainan Bielefeld University of Applied Sciences}
  {Danzhou 578101, P. R. China}
  {ruih.wan9@gmail.com}
\authorcontact{author-zhou}{Guang-Liang Zhou}
  {College of Science, Nanjing Forestry University}
  {Nanjing 210037, P. R. China}
  {guangliangzhou@126.com}
}
\end{document}